\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{longtable,booktabs,array,calc}
\usepackage{fancyvrb}
\usepackage{tikz}
\usetikzlibrary{calc}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hamilton cycles in cubic Cayley graphs of (2,3)-generated groups: five infinite families},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}

\newcommand{\Cay}{\operatorname{Cay}}

\title{Hamilton cycles in cubic Cayley graphs\\ of $(2,3)$-generated groups: five infinite families}
\author{Vamshi Jandhyala}
\date{Preprint v1, 1 January 2027; not peer reviewed}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a finite group generated by an involution $a$ and an element $b$ of order three. Whether every such
Cayley graph $\Cay(G,\{a,b,b^{-1}\})$ has a Hamilton cycle is a cubic case of the Cayley-graph form of
Lov\'asz's question: is every connected Cayley graph on at least three vertices Hamiltonian? We prove that the answer is yes, for every
generating pair, in five infinite classes of groups: when $G$ has an abelian normal subgroup with quotient $A_4$;
when $G$ has a normal subgroup $N$ of index six with $N/Z(N)\cong A_5$; when $G$ has a normal subgroup of index six
and nilpotency class at most two; when it has one of odd order and class at most three whose derived subgroup
has prime-power order; and when $G$ has an abelian normal subgroup $A$ with quotient $A_5$ whose module structure
is that of the abelian covers of the dodecahedron in which opposite faces carry opposite voltages, provided $A$
maps onto $(\mathbb Z/16)^6$. The last class has no quotient of order six, and the second and last contain
nonsolvable groups. All five proofs start from the same reduction, contracting the triangles $g\langle b\rangle$
to an arc-regular cubic graph, and then build a Hamilton cycle in an abelian or nilpotent cover from lifted cycles
joined by local switches. Finite parts of the proofs are certified by short programs that use only the standard
library of Python.
\end{abstract}


\noindent\textbf{Math. Subj. Class. (2020):} 05C45, 05C25, 20F05.

\section{Introduction}\label{sec:intro}

At the 1969 Calgary conference Lov\'asz asked whether every finite connected vertex-transitive graph has a Hamilton
path \cite{Lovasz70}. The Cayley-graph form of the question, whether every connected Cayley graph on at least three
vertices has a Hamilton cycle, is open as well; surveys of the two questions are \cite{WitteGallian84,CurranGallian96,KutnarMarusic09}.
Only four connected vertex-transitive graphs on at least three vertices are known to have no Hamilton cycle: the
Petersen graph, the Coxeter graph and the graphs obtained from them by truncation, replacing each vertex by a
triangle. All four are cubic, and none is a Cayley graph.

Cubic Cayley graphs are therefore a natural place to look, and the simplest of them are the graphs
\[
  \Cay(G,\{a,b,b^{-1}\}),\qquad G=\langle a,b\rangle,\quad a^2=b^3=1,
\]
of the finite quotients of the modular group $\mathrm{PSL}(2,\mathbb Z)\cong C_2*C_3$. The smallest example whose contracted graph is simple is
$G=A_4$ with $a=(1\,2)(3\,4)$ and $b=(1\,2\,3)$: the Cayley graph is the truncated tetrahedron, whose twelve
vertices fall into four triangles, one for each coset of $\langle b\rangle$ (Figure~\ref{fig:contract}). Glover and Maru\v{s}i\v{c}
\cite{GloverMarusic07} studied the cubic graphs $\Cay(G,\{a,x,x^{-1}\})$ of groups with a $(2,s,3)$-presentation,
$a^2=x^s=(ax)^3=1$, and proved that they have Hamilton paths, and Hamilton cycles when $|G|\equiv2\pmod4$; Glover,
Kutnar, Malni\v{c} and Maru\v{s}i\v{c} \cite{GKMM12} and Glover, Kutnar and Maru\v{s}i\v{c} \cite{GKM09} extended
the cycle result. In those graphs the \emph{product} $ax$ has order three, which makes the Cayley map have
hexagonal faces; here the generator $b$ itself has order three, so the Cayley graph is a truncation. Xiao and Zhong
\cite{XiaoZhong26} proved that every connected Cayley graph on $Q\times\mathbb Z_{p^k}$ is Hamiltonian for odd prime
powers $p^k$ and five small perfect groups $Q$, and that every connected Cayley graph of a nonsolvable group of order
less than $480$ is Hamiltonian. Among $(2,3)$-generated groups their product theorem reaches only groups $Q\times C_3$, since the
abelianisation of a $(2,3)$-generated group is a quotient of $C_6$.
Cayley graphs of groups whose commutator subgroup is cyclic of prime-power order are Hamiltonian by Keating and
Witte \cite{KeatingWitte85}, and of nilpotent groups with cyclic commutator subgroup by Ghaderpour and Morris
\cite{GhaderpourMorris14}; many of the groups below have noncyclic commutator subgroups.

The reduction used in every proof below, contracting the triangles $g\langle b\rangle$ to a cubic graph on which
$G$ acts arc-regularly, appears in Aboomahigir and Nedela \cite{AboomahigirNedela19}, with the Hamiltonicity equivalence for truncations of
cubic graphs in Alspach and Dobson \cite{AlspachDobson15}. Aboomahigir and Nedela use it, with the classification of
arc-transitive cubic graphs of small girth, to treat the case where the contracted graph has girth at most six. They list the case $b^3=1$ as one of the hard families. When $N$ in
Theorem~\ref{thm:C} is abelian, the hexagonal faces close up in $X$, which is then a honeycomb toroidal graph; that
subcase is therefore covered by the theorem of Yang, Evans, Lai and Megson \cite{YangEtAl04} (see also Alspach's
survey \cite{Alspach20}), and the content of Theorems~\ref{thm:C} and~\ref{thm:D} is the nonabelian kernel. The spanning
trees of hexagonal faces in those proofs form a $3$-uniform hypergraph problem of the kind governed by the Pfaffian
matrix-tree theorem of Masbaum and Vaintrob \cite{MasbaumVaintrob02}; the proofs here construct the trees directly, and
the circulant rank calculation they use is specific to this setting. The modules behind Theorem~\ref{thm:E} are
related to the elementary abelian coverings of the dodecahedron classified by Jones \cite{Jones15}, and the central extensions of $A_5$ used in Theorem~\ref{thm:B} are classical (see
\cite[\S6.9]{Weibel94}). On the computational side, McKay found Hamilton cycles in all cubic Cayley graphs on at most
$5{,}000$ vertices (reported by Royle \cite{RoyleMO}), and Conder, Poto\v{c}nik and Poto\v{c}nik \cite{CensusCubicET26} list Hamilton cycles for all cubic
edge-transitive graphs on at most $10{,}000$ vertices other than the Petersen and Coxeter graphs; since $X$ is
arc-transitive, is simple unless $G\cong C_6$ or $S_3$ (then $X$ is a triple edge and the Cayley graph is a prism),
and neither exceptional graph has an arc-regular group of automorphisms (the arc counts $30$ and $84$
would need subgroups of those orders in $S_5$ and $\mathrm{PGL}(2,7)$, and there are none), this settles every
$(2,3)$-generated group of order at most $30{,}000$.

Two further results meet the families below in special cases. When $|G|=3\cdot2^k$, a Sylow $2$-subgroup of $G$
meets every conjugate of $\langle b\rangle$ trivially and has order $|G|/3$, so it acts regularly on the contracted
graph $X$ of \S\ref{sec:contract}; then $X$ is a Cayley graph of a $2$-group and is Hamiltonian by Witte's theorem
\cite{Witte86}. Maghsoudi, Maru\v{s}i\v{c} and Miraftab \cite{MMM26} have since announced that every connected
vertex-transitive graph of prime-power order is Hamiltonian. This settles Theorems~\ref{thm:A} and~\ref{thm:C} when
$N$ is a $2$-group, and the point of those two theorems is the case where $|N|$ has an odd prime factor. Cayley graphs
whose order has a very short factorisation are Hamiltonian: order $kp$ with $k<32$, $k\ne24$, and several other
patterns, by Kutnar, Maru\v{s}i\v{c}, Morris, Morris and \v{S}parl \cite{KMMMS12}, and order $kp$ with $k<48$ by
Morris and Wilk \cite{MorrisWilk20}; this covers the groups of Theorems~\ref{thm:A} and~\ref{thm:C} in which
$N$ has prime order.

\subsection{Results}

Throughout, $G=\langle a,b\rangle$ is finite with $|a|=2$ and $|b|=3$, and ``$G$ is Hamiltonian'' means that
$\Cay(G,\{a,b,b^{-1}\})$, with right multiplication, has a Hamilton cycle. Every statement below holds for
\emph{every} such generating pair of $G$; the hypotheses are on the group alone.

\begin{theorem}\label{thm:A}
If $G$ has an abelian normal subgroup $N$ with $G/N\cong A_4$, then $G$ is Hamiltonian.
\end{theorem}

\begin{corollary}\label{cor:A}
If $G/G'\cong C_3$ and $G''$ is abelian, then $G$ is Hamiltonian.
\end{corollary}

\begin{theorem}\label{thm:B}
If $G$ has a normal subgroup $N$ of index six with $N/Z(N)\cong A_5$, then $G$ is Hamiltonian.
\end{theorem}

\begin{corollary}\label{cor:B}
If $G''\cong A_5$, then $G$ is Hamiltonian. Equivalently, $G=A_5\times M$ with $M$ metabelian is Hamiltonian
whenever it is $(2,3)$-generated.
\end{corollary}

\begin{theorem}\label{thm:C}
If $G$ has a normal subgroup $N$ of index six with $N'\le Z(N)$, then $G$ is Hamiltonian.
\end{theorem}

\begin{corollary}\label{cor:C}
$G$ is Hamiltonian if $G/G'\cong C_6$ and $G'$ has class at most two, or if $G/G'\cong C_2$ and $G''$ has class at most two.
\end{corollary}

\begin{theorem}\label{thm:D}
If $G$ has a normal subgroup $N$ of index six of odd order and nilpotency class at most three, with $N'$ of
prime-power order, then $G$ is Hamiltonian. The same holds if $N$ has odd order and class at most three with
$N/N'\cong(\mathbb Z/n)^2$ and $N'\cong(\mathbb Z/q)^3$.
\end{theorem}

\begin{theorem}\label{thm:E}
Suppose $G$ has an abelian normal subgroup $A$ such that
\begin{enumerate}[label=(\roman*)]
\item $G/A\cong A_5$;
\item $A$ maps onto $(\mathbb Z/16)^6$;
\item for a subgroup $P$ of order five of $A_5$, an element of $N_{A_5}(P)\setminus P$ acts on the fixed
subgroup $A^P$ by negation.
\end{enumerate}
Then $G$ is Hamiltonian.
\end{theorem}

Each class is infinite, and the classes are genuinely different: \S\ref{C:infinite-examples-and-scope},
\S\ref{D:a-family-realising-the-hypotheses} and \S\ref{E:realisation-and-comparison} give explicit families of
groups lying in one class and outside the earlier ones. In particular Theorems~\ref{thm:B} and~\ref{thm:E} contain
nonsolvable groups, the groups of Theorem~\ref{thm:E} have no quotient of order six and none onto $A_4$, and
condition~(iii) is equivalent to $A$ being an equivariant quotient of a fixed signed permutation module of rank six
(\S\ref{E:an-equivalent-module-condition}).

\subsection{Method}

All five proofs begin with the same reduction (Lemma~\ref{lem:contract}): the triangles $g\langle b\rangle$ can be
contracted, and the Cayley graph is Hamiltonian exactly when the resulting cubic graph $X$ is, a graph on which $G$
acts regularly on arcs. Under each hypothesis, $X$ is a regular cover of a small graph with an abelian or
class-two or class-three nilpotent group of deck transformations: of $K_4$ in Theorem~\ref{thm:A}, of the dodecahedron
in Theorem~\ref{thm:E}, and of a bipartite graph on two copies of a group of order at most $240$, or of an abelian
group, in Theorems~\ref{thm:B}--\ref{thm:D}. A Hamilton cycle is then built from the lifts of one base cycle, joined
by local \emph{switches}: alternating cycles that delete some lifted edges and insert chords, reducing the number of
cycles (Figure~\ref{fig:switch}). Theorems~\ref{thm:A},~\ref{thm:B} and~\ref{thm:E} use rectangular or box-shaped switch patterns certified by
finite computation; Theorems~\ref{thm:C} and~\ref{thm:D} use spanning trees of hexagonal faces, whose boundaries are
Hamilton cycles in an abelian quotient, and a lifting argument in which the boundary's product must generate the
fibre.

The finite certificates and their checkers are in the ancillary files (\S\ref{sec:comp}). Every checker uses only
the Python standard library and tests positive certificates. For the switch certificates of Theorems~\ref{thm:A},
\ref{thm:B} and~\ref{thm:E} it builds the graph, applies the listed edge changes and traverses the result; for the
small cases it replays each listed word as a closed walk and checks that it visits every vertex once; for
Theorems~\ref{thm:C} and~\ref{thm:D} it checks the stated arithmetic and parameter-domain conditions. No solver enters
any proof.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9,
  v/.style={circle,fill=black,inner sep=1.3pt},
  cyc/.style={line width=1.4pt,black!70},
  del/.style={line width=1.2pt,black!70,dashed},
  ins/.style={line width=2pt,black}]
\begin{scope}
\draw[cyc] (1.5,2.2) .. controls (-0.5,2.2) and (-0.5,3.6) .. (1.5,3.6) -- (4.5,3.6) .. controls (6.5,3.6) and (6.5,2.2) .. (4.5,2.2);
\draw[cyc] (1.5,0.8) .. controls (-0.5,0.8) and (-0.5,-0.6) .. (1.5,-0.6) -- (4.5,-0.6) .. controls (6.5,-0.6) and (6.5,0.8) .. (4.5,0.8);
\draw[cyc] (1.5,2.2)--(2.4,2.2) (3.6,2.2)--(4.5,2.2) (1.5,0.8)--(2.4,0.8) (3.6,0.8)--(4.5,0.8);
\draw[cyc] (2.4,2.2)--(3.6,2.2); \draw[cyc] (2.4,0.8)--(3.6,0.8);
\draw[line width=0.5pt,black!45] (2.4,2.2)--(2.4,0.8) (3.6,2.2)--(3.6,0.8);
\node[v,label=above:$u$] at (2.4,2.2) {}; \node[v,label=above:$v$] at (3.6,2.2) {};
\node[v,label=below:$x$] at (2.4,0.8) {}; \node[v,label=below:$y$] at (3.6,0.8) {};
\node at (3,-1.3) {two cycles};
\end{scope}
\draw[->,line width=0.8pt] (6.6,1.5) -- node[above]{switch} (7.8,1.5);
\begin{scope}[xshift=8.4cm]
\draw[cyc] (1.5,2.2) .. controls (-0.5,2.2) and (-0.5,3.6) .. (1.5,3.6) -- (4.5,3.6) .. controls (6.5,3.6) and (6.5,2.2) .. (4.5,2.2);
\draw[cyc] (1.5,0.8) .. controls (-0.5,0.8) and (-0.5,-0.6) .. (1.5,-0.6) -- (4.5,-0.6) .. controls (6.5,-0.6) and (6.5,0.8) .. (4.5,0.8);
\draw[cyc] (1.5,2.2)--(2.4,2.2) (3.6,2.2)--(4.5,2.2) (1.5,0.8)--(2.4,0.8) (3.6,0.8)--(4.5,0.8);
\draw[del,black!30] (2.4,2.2)--(3.6,2.2) (2.4,0.8)--(3.6,0.8);
\draw[ins] (2.4,2.2)--(2.4,0.8) (3.6,2.2)--(3.6,0.8);
\node[v,label=above:$u$] at (2.4,2.2) {}; \node[v,label=above:$v$] at (3.6,2.2) {};
\node[v,label=below:$x$] at (2.4,0.8) {}; \node[v,label=below:$y$] at (3.6,0.8) {};
\node at (3,-1.3) {one cycle};
\end{scope}
\end{tikzpicture}
\caption{The simplest switch. The alternating cycle $u\,v\,y\,x$ has two edges $uv$, $xy$ on different cycles of a
$2$-factor and two edges $ux$, $vy$ off it. Deleting the first pair and inserting the second joins the two cycles
into one. The proofs use longer alternating cycles of the same kind, placed at lifts of one base configuration, and
arrange them so that together they join all the cycles into one.}
\label{fig:switch}
\end{figure}

\section{The contraction}\label{sec:contract}

\begin{lemma}\label{lem:contract}
Let $G=\langle a,b\rangle$ with $|a|=2$, $|b|=3$, and let $X$ be the graph whose vertices are the left cosets
$g\langle b\rangle$, with one edge $\{g\langle b\rangle,ga\langle b\rangle\}$ for each pair $\{g,ga\}$, $g\in G$
(parallel edges allowed), so that $X$ is cubic. Then $\Cay(G,\{a,b,b^{-1}\})$ has a Hamilton cycle if and only if $X$ has one, where a pair of parallel
edges counts as a cycle on two vertices.
\end{lemma}

\begin{proof}
With right multiplication, the cosets $g\langle b\rangle$ are triangles of the Cayley graph and the $a$-edges form a
perfect matching between distinct triangles, since $a$ is an involution outside $\langle b\rangle$. Contracting the
triangles and keeping the matching edges gives $X$, which is cubic. A Hamilton cycle of the Cayley graph crosses the
edge cut around each triangle a positive even number of times, hence exactly twice, so it contracts to a Hamilton
cycle of $X$. Conversely a Hamilton cycle of $X$ selects two distinct matching endpoints in each triangle, and going
between them through the third vertex of the triangle expands it to a Hamilton cycle of the Cayley graph.
\end{proof}

Figure~\ref{fig:contract} shows the smallest example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,
  v/.style={circle,fill=black,inner sep=1.3pt},
  ham/.style={line width=2.2pt,black!70},
  thin/.style={line width=0.6pt,black!55}]
\begin{scope}
\coordinate (P1) at (0,0); \coordinate (P2) at (4,0); \coordinate (P3) at (4,4); \coordinate (P4) at (0,4);
\foreach \i in {1,2,3,4} \foreach \j in {1,2,3,4} {
  \ifnum\i=\j\else \coordinate (c\i\j) at ($(P\i)!1.15cm!(P\j)$); \fi }
\foreach \i/\j/\k in {1/2/3,1/2/4,1/3/4,2/1/3,2/1/4,2/3/4,3/1/2,3/1/4,3/2/4,4/1/2,4/1/3,4/2/3}
  { \draw[thin] (c\i\j)--(c\i\k); }
\foreach \i/\j in {1/2,1/3,1/4,2/3,2/4,3/4} { \draw[thin] (c\i\j)--(c\j\i); }
\draw[ham] (c14)--(c13)--(c12)--(c21)--(c24)--(c23)--(c32)--(c31)--(c34)--(c43)--(c42)--(c41)--cycle;
\foreach \i in {1,2,3,4} \foreach \j in {1,2,3,4} { \ifnum\i=\j\else \node[v] at (c\i\j) {}; \fi }
\node at (2,-0.75) {$\Cay(A_4,\{a,b,b^{-1}\})$};
\end{scope}
\draw[->,line width=0.8pt] (5.0,2) -- node[above]{contract} (6.4,2);
\begin{scope}[xshift=7.4cm]
\coordinate (Q1) at (0,0); \coordinate (Q2) at (4,0); \coordinate (Q3) at (4,4); \coordinate (Q4) at (0,4);
\draw[thin] (Q1)--(Q3) (Q2)--(Q4);
\draw[ham] (Q1)--(Q2)--(Q3)--(Q4)--cycle;
\foreach \i in {1,2,3,4} \node[v,inner sep=2pt] at (Q\i) {};
\node at (2,-0.75) {$X=K_4$};
\end{scope}
\end{tikzpicture}
\caption{Lemma~\ref{lem:contract} for $G=A_4$, $a=(1\,2)(3\,4)$, $b=(1\,2\,3)$. The Cayley graph is the truncated
tetrahedron: each coset $g\langle b\rangle$ is a triangle, and the $a$-edges join triangles in the pattern of
$K_4$. A Hamilton cycle (thick) enters and leaves each triangle once, through two of its three corners, so it
contracts to a Hamilton cycle of $X$, and every Hamilton cycle of $X$ expands back in exactly one way.}
\label{fig:contract}
\end{figure}

The group $G$ acts on $X$ by left multiplication, regularly on arcs: the stabiliser of the vertex $\langle b\rangle$
is $\langle b\rangle$, which permutes its three arcs cyclically, and $a$ reverses the arc
$(\langle b\rangle,a\langle b\rangle)$. If $N$ is a normal subgroup meeting every conjugate of $\langle b\rangle$
trivially, then $N$ acts freely on the vertices of $X$. It may still reverse edges (for $G=A_4$ and $N=V_4$, each
involution of $N$ reverses two edges of $K_4$), so in general $X$ is a regular cover, with deck group $N$, of the
quotient $X/N$ taken as a graph with semiedges. In every proof below the base graph is named explicitly.

\section{Abelian covers of $K_4$: proof of Theorem~\ref{thm:A}}\label{sec:A}

\subsection{Reduction and cover coordinates}\label{A:reduction-and-cover-coordinates}

By Lemma~\ref{lem:contract} it suffices to find a Hamilton cycle in the contracted graph $X$.

For Theorem A, the images of \(a,b\) generate \(A_4\), hence still have orders 2 and 3. In the natural action on four points the image of \(\langle b\rangle\) is a point stabiliser. The image of \(a\) moves that point, and its three possible neighbours obtained by first acting with a power of \(b\) are all distinct. Thus the contracted graph downstairs is \(K_4\). Each vertex of \(X\) has exactly one neighbour above each of the three other points. The left action of \(N\) is free on vertices since \(N\) meets each conjugate of \(\langle b\rangle\) trivially, and transitive on each fibre by the coset description. The action of \(G\) lifts \(A_4\). Connectivity follows from generation.

Now work with such a cover and write the abelian deck group additively as \(A\). Pick a lift of vertex 0 and lift the tree path \(0123\) from it. Translate the four representatives by \(t\in A\) to label all vertices \((i,t)\). Each oriented edge downstairs adds a fixed element of \(A\), its \emph{voltage}, and reversal negates that element. The tree edges have zero voltage. Write
\[
  30\mapsto z,\qquad 02\mapsto x,\qquad 13\mapsto y.
\]
These generate \(A\) by connectivity. Use the same letters before quotienting for the formal integral cycles \(30123\), \(0210\), \(1321\), respectively, with each string ending at its starting point. They form a basis of the integral cycle group \(D\) since subtracting the indicated multiples kills all non-tree edges and no nonzero circulation is supported on a tree. So \(A=D/L\) for the kernel \(L\) of the voltage map.

The action of \(A_4\) preserves \(L\). Indeed a closed walk of zero voltage lifts closed, and applying a lift of a permutation gives another such walk. Any integral cycle can be represented by a closed walk by concatenating based representatives of the three generators and their reverses, using out-and-back tree paths to change basepoint.

Use the three oriented Hamilton squares as rational coordinate vectors
\[
 z=01230,\qquad c=01320=y-x,\qquad d=02130=x+y+z.
\]
Thus \(x=(-z-c+d)/2\) and \(y=(-z+c+d)/2\). In coordinates \((z,c,d)\),
\[
 D=\mathbb Z^3+\mathbb Z(1/2,1/2,1/2).
\]
The double transposition interchanging opposite vertices of one square fixes that oriented square and reverses the other two, as seen by applying it to the strings. The three double transpositions therefore give the three sign changes fixing one axis and negating the other two. A 3-cycle cyclically permutes the axes up to signs (the three omitted perfect matchings are cyclically permuted).

Let \(m\) be the order of \(z\) in \(A\). It is the common order of all three axes. Thus \(m\mathbb Z^3\subseteq L\). Adding a vector of \(L\) to its image under a double transposition isolates twice one coordinate. It follows that \(L\subseteq (m/2)\mathbb Z^3\). Modulo \(m\mathbb Z^3\) this gives a cyclically invariant binary subspace containing no unit vector by minimality of \(m\). A weight-two vector forces all three weight-two vectors, and a weight-three vector together with a weight-two vector would give a unit vector. This exhausts the possibilities.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Generators added to \(m\mathbb Z^3\) to give \(L\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Restriction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\lvert V(X)\rvert=4[D:L]\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
P & none & any \(m\) & \(8m^3\) \\
B & \((m/2)(1,1,1)\) & any \(m\) & \(4m^3\) \\
F & \((m/2)(1,1,0)\) and its cyclic shifts & even \(m\) & \(2m^3\) \\
\end{longtable}
}

Here \([D:L]\) denotes the index of \(L\) in \(D\). For F, odd \(m\) would give mixed integral and half-integral coordinates outside \(D\). This short calculation suffices for the proof. Conder and Ma~\cite{ConderMa} classify the arc-transitive abelian regular covers of $K_4$ (among four small cubic graphs); only the short calculation above is needed here.

\subsection{A grid of lifted squares}\label{A:a-grid-of-lifted-squares}

In \(A/\langle z\rangle\), use representatives \(i x+j y\) with \(0\le i<W\), \(0\le j<H\). The sizes are

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Type & \(W\) & \(H\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
P & \(2m\) & \(m\) \\
B & \(m\) & \(m\) \\
F & \(m\) & \(m/2\) \\
\end{longtable}
}

To verify this, project \(D\) onto the last two axes. Its kernel is exactly \(\mathbb Z z\). The image of \(p x+q y\) is \(((q-p)/2,(p+q)/2)\). For P a relation requires \(q-p,p+q\) divisible by \(2m\), so \(m\mid q\) and for \(q=0\) we need \(2m\mid p\). For B these two numbers must be multiples of \(m\) with quotients of the same parity, equivalent to \(m\mid p,q\). For F they must simply be multiples of \(m\), so \(m/2\mid q\) and for \(q=0\) we need \(m\mid p\). Thus the proposed representatives are distinct in every case. Their number is \(|A|/m\), so they suffice.

Call each \((i,j)\) a column. Its \(4m\) vertices, in cyclic order, are
\[
 (i,j,4t+r)\quad\longleftrightarrow\quad (r,ix+jy+tz),\qquad r=0,1,2,3,\quad t\in\mathbb Z/m.
\]
The cycle edges run between consecutive levels. In addition we have the edges
\[
 (i,j,4t)\sim(i+1,j,4t+2),\qquad
 (i,j,4t+1)\sim(i,j+1,4t+3)
 \tag{1}
\]
whenever both columns are in the rectangle. We may ignore all other edges. In particular there is no assumption that the grid closes without a shift.

\subsubsection{Finite rectangle lemma}\label{A:finite-rectangle-lemma}

Take a \(w\times h\) rectangle of new columns, \(3\le w,h\le5\), indexed from \((0,0)\). On each use consecutive levels \(0,\ldots,k-1\) and edges (1) within this range. Add a closing edge from last to first in each new column, required to be used.

\begin{itemize}
\item
  For a \textbf{root}, take \(k=16\) except that \(w=h=3\) uses \(k=20\). There is a Hamilton cycle containing all the required edges.
\item
  For an \textbf{attachment}, take \(k=16\). Adjoin the same levels of two old columns either at \((-1,0),(-1,1)\) or at \((0,-1),(1,-1)\). Include (1) also on this enlarged set. There are no closing edges in the old columns. Number their ends \(0,1,2,3\) in the listed column order, first level then last. There are spanning disjoint paths with either of the following endpoint matchings, using all the required edges and with no extra circuit.
  \[
   M_0=\{03,12\},\qquad M_1=\{02,13\}.
  \]
\end{itemize}

\textbf{Proof by explicit finite certificates.} The following completely specifies how to check \texttt{verify/r1/cuts.json}, also implemented in \texttt{tile} in \texttt{verify/r1/verify.py}. The four digits of a key are \(w,h,s,p\). Use \(s=0\) for the root, 1 for the two columns on the left, 2 for those below, and \(p\) for the matching index (0 for a root). Number new columns in lexicographic \((i,j)\) order, then old columns in the order above. Vertex number \(k\ell+n\) denotes level \(n\) in column \(\ell\), starting at zero.

Start with just column edges and the required closing edges. For each listed \(u\) delete \(\{u,u+1\}\). Check these are disjoint edges inside the level range of a column. For every endpoint of every deleted edge insert its unique edge (1), once per pair. Check that the mate is present and is another deleted endpoint. Equivalently, for level residues \(0,1,2,3\) the column displacements are east, north, west, south respectively, and the level changes by \(+2,+2,-2,-2\) respectively. Check all degrees are two except the listed old ends, of degree one. Traverse components. Require one component for a root, and exactly two with the prescribed pairs of ends for an attachment. These tests prove the lemma because a connected finite simple 2-regular graph is a cycle and a connected graph of maximum degree two with two degree-one vertices is a path. The ancillary output \texttt{verify/r1/verify.out} records the result for every key. No solver correctness assumption enters this check. \(\square\)

\subsubsection{Assembly}\label{A:assembly}

For \(m\ge9\) split each dimension into lengths 3, 4 and 5. Every integer at least 3 is possible, by subtracting 3 until in \([3,5]\). For F we have \(m\ge10\) here. When \(m=8\), both dimensions in every case are multiples of four, so use only fours. This avoids the exceptional root of length 20 when two bands of 16 just fit.

Make a tree on the rectangles. Start at the bottom left. Each rectangle with a left neighbour has that neighbour as parent. In the first column of rectangles use the neighbour immediately below as parent, except at the root. Following parents decreases the sum of grid indices and reaches the root. Use the first \(k\) levels at even tree depth, and the last 16 at odd depth. These ranges are disjoint for parent and child, including when \(m=9\) and the root uses 20. Their starting levels are multiples of four.

Use the root certificate. Replace each required closing edge by the remaining arc of its column through every unused level, in cyclic order. This gives one cycle spanning the root. At any subsequent step take a child of an already built rectangle. Its two old columns are in the parent. The indicated intervals in them are still intact subpaths of the current cycle. Indeed the parent's construction left the complementary band intact, and the only possible two children use disjoint pairs of columns. The right child uses the lowest two columns along the right side, the upper child the leftmost two along the top. Both dimensions are at least three.

Delete the interiors and edges of these two subpaths, retaining their ends. The remainder of the cycle pairs the four ends by one of \(M_0,M_1\). It cannot pair the two ends of the same subpath since that would have made a separate cycle. Use the attachment certificate for the \textbf{other} matching. Expand the required closing edges of the new columns as at the root. The two pairings together form one 4-cycle on the ends, so the union is a single cycle through all old and new vertices. This also leaves the complementary levels of the new columns available for their own children. Induction proves the graph theorem for \(m\ge8\).

The assembly argument only needs (1) on a rectangle of distinct columns exhausting \(A/\langle z\rangle\). It also applies with no symmetry whenever such representatives exist with \(W,H\ge3\) and \(m\ge9\).

\subsection{The 17 small covers}\label{A:the-17-small-covers}

For \(1\le m\le7\) there are seven cases each of P and B and three of F. In \texttt{verify/r1/small.txt} each line gives \(m\), the type and a word on \(0,1,2,3\). Start above 0 at voltage zero. Each digit is the next base vertex. Add the voltage from \S\ref{A:reduction-and-cover-coordinates} on each step, in doubled coordinates so that \(z=(2,0,0), x=(-1,-1,1), y=(-1,1,1)\). Reduce modulo \(2m\) in each coordinate. For B one may additionally add \((m,m,m)\) to clear the high half of coordinate one. For F one may add \((m,0,m)\) and \((0,m,m)\) to clear the high halves of coordinates one and two. These representatives are unique because each nonzero allowed extra shift changes a cleared half.

The check in \texttt{check\_walk} requires each step to be an edge, all pre-step vertices distinct, the final vertex equal to the start and the length equal to the table in \S\ref{A:reduction-and-cover-coordinates}. All 17 words pass. This proves the remaining finite cases and hence Theorem A.

\subsection{Why the group class is infinite}\label{A:why-the-group-class-is-infinite}

\textbf{Explicit split examples.} For any odd \(m\ge3\), let \(V=(\mathbb Z/m)^3\) with standard basis \(e_1,e_2,e_3\). Let \(D_i\) fix basis vector \(i\) and negate the other two, and let \(T\) cycle the basis vectors in order. The group \(\langle D_1,T\rangle\) is the Klein four group of even sign changes extended by the cyclic permutation of its three nonidentity elements, hence is \(A_4\). In \(V\rtimes A_4\) take
\[
 a=(e_2,D_1),\qquad b=(0,T).
\]
Their orders are two and three. For \(a'=bab^{-1}=(e_3,D_2)\), the product \(aa'\) has translation \(e_2-e_3\) and linear part \(D_3\). Thus \((aa')^2\) is translation by \(-2e_3\). Conjugating by \(b\) and using oddness gives all of \(V\), and the images generate \(A_4\). This proves generation explicitly.

\textbf{Homology examples including even periods.} For each \(m\ge1\) take \(A=D/mD\) with the voltages above. This is type B and \(A\cong (\mathbb Z/m)^3\). The cover is connected because the three fundamental cycles generate \(A\). Every permutation of the four points preserves \(mD\) and lifts. Here is a direct justification. Choose any lift of the image of the basepoint. Send an endpoint reached by a walk from the fixed basepoint lift to the endpoint reached by the permuted walk from the chosen image lift. Two walks to the same vertex give a closed difference walk of circulation in \(mD\), so the endpoint is well-defined. The inverse permutation with the corresponding basepoint choice gives an inverse, and appending one edge shows adjacency is preserved.

Let \(G_m\) be the group of all lifts of elements of \(A_4\). A lift is determined by the image of one vertex by unique path lifting. The kernel consists exactly of the translations by \(A\). Downstairs \(A_4\) acts regularly on the 12 ordered edges, since an even permutation fixing two distinct points must be the identity. Upstairs the translations act regularly on each fibre of an ordered edge. Hence \(G_m\) acts regularly on ordered edges, and \(|G_m|=12m^3\).

Fix an ordered edge \(e=(u,v)\). The element \(a\) sending it to \((v,u)\) has order two by regularity. The stabiliser of \(u\) acts regularly on the three outgoing edges, so a generator \(b\) has order three. From any \(g e\), right multiplication by \(b\) cycles the choices at its tail and right multiplication by \(a\) reverses it. Connectivity lets these moves reach every ordered edge, proving generation. This also describes the Cayley graph as the triangle expansion of the cover. Thus the theorem supplies actual generating pairs of unbounded order. In the homology family \(m>1\) the voltage of any single square generates only \(m\) of the \(m^3\) sheets.

\subsection{Proof of Corollary~\ref{cor:A}}
The subgroup $G'$ is generated by the three conjugates $b^iab^{-i}$, $i=0,1,2$: they lie in $G'$ and generate a
normal subgroup with cyclic quotient of order at most three. Thus $V=G'/G''$ is an elementary abelian $2$-group
spanned by a triple permuted cyclically by conjugation $T$ by $b$. The group $G/G''$ is the semidirect product of $V$
by $\langle bG''\rangle$, and killing $b$ gives the abelian quotient $V/(T-I)V$, which is zero because $G/G'\cong C_3$
is generated by the image of $b$. Hence $T-I$ is onto, and $(I+T+T^2)(T-I)=0$ shows that the triple sums to zero.
The span is nonzero, since otherwise $G'=G''$ is abelian and perfect, hence trivial, which is impossible as
$a\in G'$. It has dimension two, since the only automorphism of a one-dimensional space over $\mathbb F_2$ is the
identity. The cyclic permutation of the three nonzero vectors of a Klein four group gives $G/G''\cong A_4$, and
Theorem~\ref{thm:A} applies with $N=G''$. \qed

\section{An $A_5$ factor: proof of Theorem~\ref{thm:B} and Corollary~\ref{cor:B}}\label{sec:B}

\subsection{Two finite groups and a test on pairs}\label{B:two-finite-groups-and-a-test-on-pairs}

Write \(F_0=A_5\), \(F_1=\mathrm{SL}_2(\mathbb F_5)\). Call a pair \((u,v)\) in \(F\) eligible if
\[
          \langle u,v\rangle=F,\qquad |u|=|v|=|vu^{-1}|.
\]

Here are the finite facts needed. Permutations multiply by composition, the right factor acting first. For \(F_0\) put
\[
 \alpha=(0\,1)(2\,3),\quad \beta=(1\,2\,4),\qquad
 T_j=\beta^j\alpha\beta^j\quad(0\le j\le2).
\]
Take \(u=T_1T_0^{-1}\), \(v=T_2T_0^{-1}\). For \(F_1\) take
\[
 T_0=I,\quad T_1=U=\begin{pmatrix}4&4\\0&4\end{pmatrix},
 \qquad T_2=V=\begin{pmatrix}4&0\\1&4\end{pmatrix}.
\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  In \(F_0\) there are 120 eligible ordered pairs, precisely the simultaneous \(S_5\) conjugates of \((u,v)\). Their entries have order 5.
\item
  \(F_1\) is perfect and has a surjection \(\pi\) onto \(F_0\) taking \(U,V\) to \(u,v\) with kernel \(\{I,-I\}\). Its eligible ordered pairs project bijectively to those in \(F_0\) and have entries of order 10.
\end{enumerate}

\textbf{Finite proof.} Here and below the exact algorithms are included so that the small enumerations can also be checked independently. In \texttt{group\_checks} in \texttt{verify/r2/verify.py}, start a list with the identity. For each entry in order, append any unseen right products by the ordered list \(T_0,T_1,T_2\) in the first case, \(U,V\) in the second. The sizes are 60 and 120. All the permutations are even and all matrices have determinant one. There are \((25-1)5=120\) determinant-one matrices by choosing a nonzero first column, then solving one nonzero linear equation. Thus the lists exhaust the groups.

For every ordered pair in each list, test the three orders by repeated multiplication and generation by the same list procedure using the pair. Compare the resulting first set with all 120 conjugates. On the second list assign the identity image first and propagate the images by right multiplication by \(u,v\) along \(U,V\). Check consistency, the full multiplication table, the image and kernel, and that the eligible pairs have the asserted images and cardinality. Generate from all \(xy(yx)^{-1}\) to check perfectness. The outputs are in \S\ref{sec:comp}.

We will use that all eligible pairs are equivalent under automorphisms also for \(F_1\). Here is an elementary central extension argument giving this and the needed group classification.

\textbf{Central extension lemma.} If \(J\) is finite and \(J/C\cong A_5\) for \(C\) central, then \(E=J'\) is perfect, maps onto \(A_5\), and has kernel of size at most two in that map. It is isomorphic over \(A_5\) to \(F_0\) or \(F_1\). Every automorphism of \(A_5\) lifts to \(F_1\).

\textbf{Proof.} Recall that \(A_5\) is nonabelian simple. For example, its nonidentity conjugacy class sizes are \(15,20,12,12\) by counting double transpositions, 3-cycles and the two classes of 5-cycles (centralisers in \(A_5\) of sizes \(4,3,5\)). No proper nonempty subcollection has sum one less than a divisor of 60. Thus \(A_5\) is perfect. It follows that \(J=EC\) and \(E=[EC,EC]=E'\).

For a prime \(p\) let \(H\) be the inverse image of a Sylow \(p\)-subgroup of \(A_5\), trivial if \(p\nmid60\). For \(c\in C\cap J'\) one has \(c^{[J:H]}\in H'\). Indeed, choose representatives \(r_i\) of \(H\backslash J\) and write \(r_i g=h_i(g)r_{\sigma_g(i)}\). The product of the \(h_i(g)\) in \(H/H'\) is a homomorphism, by multiplying these equations and reindexing by the permutation. It kills \(J'\) and takes a central \(c\in C\) to the class of \(c^{[J:H]}\). Since the index is prime to \(p\), every element of \(p\)-power order in \(C\cap J'\) belongs to \(H'\).

For odd \(p\), \(H/C\) is cyclic, hence \(H\) is abelian. For \(p=2\) the quotient is a Klein four group. Two lifts \(x,y\) generate \(H\) together with \(C\), their commutator is central, and its square is trivial because \(x^2\in C\). Killing this commutator makes \(H\) abelian. Thus \(|H'|\le2\), proving the bound.

If \(|E|=120\) form the subgroup of \(E\times F_1\) consisting of pairs with the same image in \(A_5\). Its kernel over \(A_5\) is central. Its derived group has order at most 120 by the bound just proved and projects onto both perfect factors, so both projections of that derived group are isomorphisms. This identifies the extensions. Taking two copies of \(F_1\) with one projection composed with any given automorphism proves lifting (or use the inverse automorphism). The assertion on eligible pairs now follows by their bijective projection. \(\square\)

\subsection{The graph lemma}\label{B:the-graph-lemma}

\textbf{Lemma.} Let \(F\) be either group of \S\ref{B:two-finite-groups-and-a-test-on-pairs}, \((u,v)\) eligible, and let \(D=\langle x,y\rangle\) be finite abelian, written additively. On two copies of \(F\times D\) join each white \((g,t)\) to the three black vertices
\[
                (g,t),\quad (gu,t+x),\quad (gv,t+y).
\]
This graph has a Hamilton cycle.

\textbf{Choice of coordinates.} Think of the three labels as \((T_i,h_i)\), initially \((1,0),(u,x),(v,y)\). We can permute the labels and then normalise the new first one by multiplying every black group coordinate on the right by \(T_0^{-1}\) and subtracting \(h_0\) from every black abelian coordinate. Eligibility persists. Indeed the orders are those of the three relative products \(T_iT_j^{-1}\) up to inversion, and the subgroup generated by all relative products is unchanged. Likewise the abelian differences still generate.

Permute so that the difference corresponding to \(z\) below has maximum order among \(x,y,x-y\) before renaming. This is possible since \(z\) will be a signed difference of two distinct colour labels in the formal coordinates. By \S\ref{B:two-finite-groups-and-a-test-on-pairs} apply an automorphism to put the normalised group pair into the displayed standard form. Undo the group normalisation on the black side to use exactly \(T_0,T_1,T_2\) from \S\ref{B:two-finite-groups-and-a-test-on-pairs}. Denote the new abelian labels by \(0,x,y\).

Use formal increments \(0,e_1,e_2\) in \(\mathbb Z^2\) on the three colours from white to black and negate them on reversal. Evaluate \(e_1,e_2\) as \(x,y\) in \(D\). Forgetting \(D\) gives the base on \(n=2|F|\) vertices. With the group lists of \S\ref{B:two-finite-groups-and-a-test-on-pairs} (indexed from 0), number the two vertices at entry \(i\) by \(2i\) white and \(2i+1\) black.

There is a Hamilton polygon \(P=(P_0,\ldots,P_{n-1})\) on each base, starting at 0, with total increment \(z\) as follows. The two lists are the first components of the two records of \texttt{verify/r2/witness.json}. A second vector \(d\) completes the basis.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rcc@{}}
\toprule\noalign{}
\(n\) & \(z\) & \(d\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
120 & \((1,-1)\) & \((0,-1)\) \\
240 & \((-1,0)\) & \((0,1)\) \\
\end{longtable}
}

To check, test that \(P\) is a permutation, look up each of its edges by the three group products, and check that the signed increments, including the closing edge back to vertex 0, sum to \(z\). In both rows \(\det(d,z)=1\).

Use \(d,z\) also for their images in \(D\). Write
\[
 m=|z|,\qquad w=[D:\langle z\rangle],\qquad wd=sz,\quad 0\le s<m.
\]
Here \(|0|=1\) in additive notation. The quotient is generated by the class of \(d\), so the coordinates \(id+tz\) for \(0\le i<w\), \(0\le t<m\) are unique and exhaustive. Also \(w\le |d|\le m\) by our choice of labels.

Let \(H_j\) be the formal sum along \(P\) from position 0 to position \(j\), with \(H_0=0\). Column \(i\) at level \(nt+j\) denotes the vertex
\[
                  (P_j,\ id+tz+H_j).
\]
Levels in a column go cyclically modulo \(nm\). Consecutive levels are edges by the definition of \(H\) and \(z\). These column cycles cover every vertex exactly once. For a chord from position \(j\) to \(j'\) of increment \(\delta\) compute
\[
               H_j+\delta-H_{j'}=r_jd+b_jz
\]
in the \textbf{formal} basis. Its edge goes from \((i,nt+j)\) to
\[
                  (i+r_j,\ n(t+b_j)+j').                         \tag{1}
\]
Reducing a column \(i'+qw\) to \(i'\) adds \(qs\) to the period coordinate \(t\). These rules include all edges. A period means \(n\) consecutive levels beginning at a multiple of \(n\).

\subsubsection{Finite switch certificates}\label{B:finite-switch-certificates}

Start with separate cyclic columns. A switch deletes disjoint consecutive-level edges and adds chords at the exposed ends. The following four types all give a \textbf{single cycle}. In a finite interval closed up artificially, each artificial closing edge must remain in use.

\begin{itemize}
\item
  \textbf{Tile.} Take \(k=4,\ldots,13\) columns of seven periods each. Use (1) without either coordinate wrapping, and close each column from last to first.
\item
  \textbf{Roll.} Take \(w=2,3\) columns of 14 periods each, closing each as before. In (1) allow column reduction with shift \(s\) for each integer \(-7\le s\le7\). Do not reduce the period coordinate after that shift. Both ends must lie in the given range.
\item
  \textbf{Fold.} Start with \(2w\) intervals of eight periods each, for \(w=2,3\). Use (1) without wrapping. For each \(0\le i<w\) concatenate interval \(i\) then interval \(i+w\) and close cyclically, giving \(w\) circles. Keep both connections between intervals in each circle.
\item
  \textbf{Full.} Use the actual cyclic graph in coordinates (1), including both reductions, for all \(0\le s<m\) with either \(2\le w\le m\le6\) or \(w\in\{2,3\}\) and \(7\le m\le13\).
\end{itemize}

\textbf{Proof of the finite assertions.} For each polygon the second component in \texttt{verify/r2/witness.json} lists records \texttt{{[}mode,k,h,param,p{]}}. Here \(k\) counts intervals, \(h\) counts periods per interval, and the parameter is 0 for a tile, \(w\) for a fold, and the shift for a roll or full graph. In a full graph \((k,h)=(w,m)\).

Number the vertices of the input intervals by \(i nh+nt+j\) with interval first. The nonempty list \(p\) gives the even endpoints of chords in a cyclic order. For each \(x\) in the list compute its chord mate \(u\) by (1) with the reductions allowed by the mode. Let \(y\) be the next entry of \(p\), wrapping to the start. Test that \(u\) and \(y\) are consecutive in the same interval, permitting cyclic adjacency only in full mode. Delete \(uy\) and add \(xu\). Test all \(x,u\) are distinct, in range, and respectively even and odd. This is precisely an alternating cycle of changes.

To check the result, initialise the indicated circles. In fold mode the position of local level \(l\) of interval \(i\) is level \(l+\lfloor i/w\rfloor nh\) of circle \(i\bmod w\). Perform all changes, checking the removed edge exists and the inserted one is new. Test every degree is two and a traversal from 0 reaches the full vertex count. The algorithms \texttt{polygon}, \texttt{specs}, \texttt{edits} and \texttt{finite} in \texttt{verify/r2/verify.py} do exactly these tests and check the list of required keys. For each base all \(10+30+2+210=252\) records pass. Thus the resulting finite simple 2-regular graphs are connected, proving the assertions. \(\square\)

\subsubsection{Using the switches at arbitrary sizes}\label{B:using-the-switches-at-arbitrary-sizes}

An artificial connection kept by a switch can be replaced by a path between the same ends, provided the added interiors are disjoint from the switched vertices and from one another. This just subdivides edges of the certified cycle. In particular unused periods can always be put back on such a connection.

For \(w=1\) the column is already Hamiltonian. Use full certificates in their stated ranges. For \(w=2,3\) it remains to handle \(m\ge14\). If \(\min(s,m-s)\le7\), represent the shift by an integer in \([-7,7]\). Use the roll on the first 14 periods and restore the rest. The shift used differs from the actual one by a multiple of \(m\), so all its used chords exist. Otherwise \(8\le s\le m-8\). Place the intervals of the fold in each actual column \(i\) at periods \(0,\ldots,7\) and \(s,\ldots,s+7\), respectively. They are disjoint and in that order. The second interval represents formal column \(i+w\) since \(wd=sz\). Thus every used chord projects correctly. Fill both gaps by the actual remaining column arcs, including the case of an empty gap.

For \(4\le w\le13\) the remaining cases have \(m\ge7\). Use a single tile of width \(w\) and restore the other periods. Finally suppose \(w\ge14\), so \(m\ge14\). Write \(w-1\) as a sum of 3, 4 and 5, by subtracting 3 while the remainder is at least 6. Start with column 0 as a cycle. At each summand \(q\), put a tile of width \(q+1\) on the last column already included and the next \(q\) new ones. Alternate periods \(0,\ldots,6\) and \(7,\ldots,13\) for successive tiles.

The interval in the last old column is still an intact path since only the preceding tile could have touched that column and it used the other band. Its complementary path on the old cycle substitutes for the artificial closing edge of this interval. For every new interval the complementary column arc does the same. These paths have disjoint interiors, so the result is one cycle through all columns used so far. This proves the induction and the graph lemma. \(\square\)

\subsection{Proof of Theorem~\ref{thm:B}}\label{B:proof-of-theorem-a}

By Lemma~\ref{lem:contract} it suffices to find a Hamilton cycle in the contracted graph $X$.

In \(G/N\) the images of \(a,b\) have orders 2 and 3 by generation and the order six of the quotient. The subgroup generated by the image of \(b\) has index two. Write \(\epsilon=1\) or \(-1\) according as conjugation by the image of \(a\) fixes or inverts the image of \(b\). The vertices of \(X\) are uniquely
\[
           g\langle b\rangle\quad\text{and}\quad ga\langle b\rangle,
                  \qquad g\in N.
\]
Indeed the two types are distinguished in the quotient and \(N\) meets both relevant conjugates of \(\langle b\rangle\) trivially. From white \(g\) the three black neighbours have labels \(gt_j\) where
\[
             t_j=b^j a b^{-\epsilon j}a\in N,\qquad j=0,1,2.
\]
In fact \(gt_j a\langle b\rangle=gb^j a\langle b\rangle\). Here \(t_0=1\). Connectivity of \(X\) implies \(\langle t_1,t_2\rangle=N\), since two successive steps from white to white multiply by \(t_i t_j^{-1}\).

Write \(B\) for conjugation by \(b\). Direct multiplication in \(G\) using \(a^2=b^3=1\) gives
\[
                     B(t_1)=t_2t_1^{-1},\qquad B(t_2)=t_1^{-1}.       \tag{2}
\]
In particular \(t_1,t_2,t_2t_1^{-1}\) have equal orders, also after any \(B\)-equivariant quotient.

Set \(Z=Z(N)\), \(E=N'\). By the central extension lemma \(N=EZ\) and \(E\) is \(F_0\) or \(F_1\). We need an actual direct product for the graph lemma. Choose \(t_i=f_i c_i\) with \(f_i\in E,c_i\in Z\). Since \(B\) preserves \(E,Z\), the action induced on \(Z/(Z\cap E)\cong N/E\) satisfies \(1+B+B^2=0\) in additive notation by (2) on the two generators. On \(Z\) itself put
\[
                D=\ker(1+B+B^2:Z\longrightarrow Z).
\]
The image of \(1+B+B^2\) lies in \(Z\cap E\), of order at most two. On that intersection \(B\) is trivial and the sum acts as the identity (multiplication by 3). Consequently \(Z=(Z\cap E)\times D\), by subtracting the value of the sum from each element. Thus \(N=E\times D\) with both factors \(B\)-invariant.

Projecting the generating pair \(t_1,t_2\) onto \(E\) gives an eligible pair by (2). Projecting onto \(D\) gives an abelian generating pair. The description of \(X\) is now exactly the lemma of \S\ref{B:the-graph-lemma}. Its cycle expands through all the triangles. \(\square\)

\textbf{Another sufficient condition.} Suppose \(K\) is abelian normal with \(G/K\cong A_5\times Q\), \(|Q|=6\), and the \(A_5\) factor acts trivially on \(K\). The preimage \(N\) of \(A_5\) then has \(Z(N)=K\) since \(A_5\) is centreless. Theorem~\ref{thm:B} applies. In particular the action assumption is automatic if \(K\) can be generated by two elements. To see this, on each primary component \(P\) the action on \(P/pP\) has dimension at most two. A nontrivial action there would be faithful by simplicity. For \(p=2\) the general linear group has order at most six. For odd \(p\) a faithful Klein four subgroup would be simultaneously diagonalisable with entries \(\pm1\), forcing one of its nonidentity elements to be scalar \(-I\) and hence central in the faithful image, impossible. Finally the automorphisms acting trivially on \(P/pP\) form a \(p\)-group. Indeed for \(i\ge1\) filter by \((f-1)P\subseteq p^iP\). Successive quotients embed by \(f\mapsto f-1\) modulo \(p^{i+1}P\) into additive homomorphisms from \(P\) to \(p^iP/p^{i+1}P\), since the product of two error terms lands in \(p^{2i}P\). The filtration terminates. Thus the whole \(A_5\) action is trivial.

\subsection{Proof of Corollary~\ref{cor:B}}\label{B:proof-of-theorem-b}

Let \(F=G''\cong A_5\). We first check that \(G=F\times M\) with \(M\) metabelian. The automorphisms of \(A_5\) act faithfully on its five Sylow 2-subgroups. These are the Klein groups of double transpositions fixing a given point, permuted by inner automorphisms as in the natural faithful action. If an automorphism acts trivially on these five groups, then conjugating any inner automorphism by it gives the same permutation of the five groups. Faithfulness for inner automorphisms and trivial centre imply that the automorphism fixes every element. Thus conjugation by \(G\) gives a subgroup of \(S_5\) containing \(A_5\).

The image cannot be \(S_5\). Otherwise \(b\) would act as a 3-cycle and \(a\) as an odd involution, necessarily a transposition. Those two permutations cannot be transitive on five points. If their supports meet they miss a point, and if disjoint they preserve both supports. Hence every conjugation on \(F\) is inner. Taking \(M=C_G(F)\) gives \(G=F\times M\), and \(M''=1\). Conversely \((A_5\times M)''=A_5\) for metabelian \(M\).

Let \(r,t\) be the components of \(a,b\) in \(M\). The abelianisation of \(M\) is cyclic of order dividing six. If it has order six then \(N=F\times M'\) satisfies Theorem~\ref{thm:B}. Otherwise the following are all possibilities.

\begin{itemize}
\item
  If the abelianisation is trivial then \(M=M'\) is abelian and perfect, so trivial.
\item
  If it has order two, \(t\in M'\) and \(M'\) is generated by \(t,rtr^{-1}\). Indeed their subgroup is normal and the quotient cyclic. It is elementary abelian of exponent dividing three. Killing \(r\) maps the semidirect product \(M=M'\rtimes\langle r\rangle\) onto the coinvariants of \(M'\) under \(r\) (the quotient by all differences of an element and its conjugate). This abelian quotient is trivial since \(r\) generates the abelianisation. Hence \(R-1\) is onto for the conjugation operator \(R\). From \((1+R)(R-1)=0\) we have \(R=-1\). Thus \(M'=1\) or \(C_3\), and \(M=C_2\) or \(S_3\). The latter uses Theorem~\ref{thm:B} with \(N=F\).
\item
  If it has order three, \(r\in M'\) and \(M'\) is generated by \(t^irt^{-i}\) for \(i=0,1,2\), by the same normality argument. It is elementary abelian of exponent dividing two. The same coinvariant argument gives that \(T-1\) is onto for conjugation by \(t\), so \(1+T+T^2=0\). The three generators sum to zero. The dimension is at most two and cannot be one, since a one-dimensional binary space admits only the identity automorphism. Thus \(M=C_3\) or \(A_4\), the latter from cyclic permutation of the three nonzero vectors of a Klein four group.
\end{itemize}

For \(M=1,C_2,C_3,A_4\) it remains to check one pair per group. On \(A_5\) the involution is a double transposition and the 3-cycle must contain its fixed point and one point from each transposed pair, by transitivity. Permuting points therefore gives exactly the representative \(\alpha,\beta\) of \S\ref{B:two-finite-groups-and-a-test-on-pairs}, including the desired orientation of the 3-cycle. For \(A_4\), conjugate the 3-cycle to \((0\,1\,2)\) by a permutation of the four points. Its powers act transitively on the double transpositions. Thus \(r=\alpha\), \(t=(0\,1\,2)\) works on the first four points, with point 4 fixed. For the cyclic factors use the indicated nontrivial generator, taking \(r=\alpha\) for \(C_2\) or \(t=\beta\) for \(C_3\) and all unspecified components identity.

The four positive witnesses are in \texttt{verify/r2/words.txt}, in this order. Start at the identity pair. A digit \(j\) means multiply on the right by \(b^j a\), then take the lexicographically least permutation pair in the resulting left coset of \(\langle b\rangle\), comparing image lists from point 0. The routine \texttt{four\_cases} tests that every pre-step pair is distinct, the final pair is the identity, and the lengths are \(20,40,60,240\) respectively. These are the exact numbers \(|G|/3\) of contracted vertices. Every step is an edge of \(X\) by construction, so this proves the remaining cases. \(\square\)

\subsection{Infinite examples}\label{B:infinite-examples}

Take any \(q\ge2\) prime to three, \(D=(\mathbb Z/q)^2\) with basis \(e,f\), and \(R(e)=f\), \(R(f)=-e-f\). Then \(R\) has order three. Let
\[
 L=D\rtimes(\langle c\rangle\times\langle h\rangle),
 \qquad |c|=2,\quad |h|=3
\]
where \(c\) acts by \(-1\) and \(h\) by \(R\). Take \(r=(e,c)\), \(t=(0,h)\). These have orders two and three. The products \((t^jrt^{-j})r\) for \(j=1,2\) translate by \(f-e,-2e-f\). The determinant is 3, so they generate \(D\) and \(r,t\) generate \(L\).

In \(A_5\times L\) take \((\alpha,r),(\beta,t)\). The first components generate \(A_5\) since their words \(u,v\) from \S\ref{B:two-finite-groups-and-a-test-on-pairs} already do. The subgroup generated projects onto both factors, and its second derived group projects onto \(A_5\) and trivially onto the metabelian group \(L\). Thus it contains \(A_5\times1\) and is the whole product. This gives examples of order \(360q^2\) for Corollary~\ref{cor:B}.

For an example genuinely requiring the other perfect group in Theorem~\ref{thm:B}, replace \(c\) by an element of order four acting in the same way, obtaining \(\widetilde L\). In \(F_1\) lift \(\alpha,\beta\) through \(\pi\) to \(\widetilde\alpha,\widetilde\beta\) with squares or cubes
\[
                 \widetilde\alpha^2=-I,\qquad \widetilde\beta^3=I.
\]
Indeed a determinant-one matrix squaring to \(I\) in characteristic five is diagonalisable with eigenvalues \(\pm1\) and must be scalar, and changing sign adjusts a cube. The lifts generate \(F_1\) since their images generate and the square gives the kernel. Form
\[
 G=(F_1\times\widetilde L)/\langle(-I,(0,c^2))\rangle .
\]
The images of \((\widetilde\alpha,(e,c))\) and \((\widetilde\beta,(0,h))\) have orders two and three. They generate because before quotienting they project onto both factors (use \((t^jrt^{-j})r^{-1}\) for the translations) and the same second derived argument applies. The natural map onto \(\langle c\bmod c^2\rangle\times\langle h\rangle\) has kernel the embedded \(F_1\times D\), since \((0,c^2)\) is identified with \(-I\). Its quotient by its centre is \(A_5\) by \S\ref{B:two-finite-groups-and-a-test-on-pairs}. This gives groups of order \(720q^2\) with \(G''\cong F_1\).

\section{Class two: proof of Theorem~\ref{thm:C} and Corollary~\ref{cor:C}}\label{sec:C}

For Corollary~\ref{cor:C}, in the first case take $N=G'$. In the second, $G'$ is generated by $b$ and $aba$, since
they lie in $G'$ and generate a normal subgroup with cyclic quotient. Their images in $G'/G''$ generate an
elementary abelian $3$-group on which conjugation by $a$ interchanges the generators. The quotient identifying the
two generators is trivial, since it would extend to an abelian quotient of $G=G'\rtimes\langle a\rangle$ killing
$a$; hence their images are inverse to each other. They are not both trivial, since then $G'=G''$ would be perfect
of class at most two, hence trivial. Thus $[G:G'']=6$, and Theorem~\ref{thm:C} applies with $N=G''$.

\subsection{Coordinates and the effect of symmetry}\label{C:coordinates-and-the-effect-of-symmetry}

By Lemma~\ref{lem:contract} it suffices to find a Hamilton cycle in the contracted graph $X$.

The images of \(a,b\) in \(G/N\) still have orders 2 and 3 by generation. There is \(\epsilon=\pm1\) such that \(aba=b^\epsilon\) modulo \(N\), since the subgroup of order three is normal there. The white and black vertices of \(X\) are respectively
\[
 g\langle b\rangle,\qquad ga\langle b\rangle,\qquad g\in N.
\]
They are distinct and exhaustive by the quotient and the fact that \(N\) misses each conjugate of \(\langle b\rangle\) except at 1. From white \(g\) the black neighbours are \(gt_i\) with
\[
 t_i=b^i a b^{-\epsilon i}a,\quad i=0,1,2,\qquad (t_0,t_1,t_2)=(1,u,v).
\]
Indeed \(gt_i a\langle b\rangle=gb^i a\langle b\rangle\). Connectivity implies \(N=\langle u,v\rangle\), by following two-edge steps. This is the reduction of \S\ref{B:proof-of-theorem-a}. Write \(B,A_0\) for conjugations by \(b,a\) respectively. Direct multiplication gives
\[
 B(u)=v u^{-1},\qquad B(v)=u^{-1},\qquad A_0(t_i)=t_{\epsilon i}^{-1}.       \tag{1}
\]

Put \(z=u^{-1}v^{-1}uv\), so \(uv=vu z\). By hypothesis \(z\) is central in \(N\), and \(N'=\langle z\rangle\) since killing it makes \(N\) abelian. Write \(k=|z|\), allowing 1. The rule for multiplying \(v^j u^i z^l\) by \(v^{j'}u^{i'}z^{l'}\) adds the indices, with the extra \(ij'\) in the last one. In particular the commutator exponent of two elements is the determinant of their \((i,j)\) vectors.

Write \(D=N/N'\) additively with generators \(x,y\) the images of \(u,v\). By (1), \(x,y,y-x\) have common order \(m\). Put \(n=[D:\langle x\rangle]\). Then \(n\mid m\) and \(ny=sx\) with \(0\le s<m\). Multiplying by \(m/n\) gives \(n\mid s\). Thus for \(d=m/n\) and \(t=s/n\),
\[
 mx=0,\quad ny=ntx,\quad 0\le t<d,\qquad |D|=mn=n^2d.
\]
These are all relations by the order. Applying \(B\) to the second relation gives
\[
                     d\mid t^2-t+1.                                  \tag{2}
\]
Consequently \(d\) is odd and both \(t\) and \(t-1\) are units modulo \(d\) when \(d>1\). Commuting \(v^n u^{-nt}\in N'\) with \(u\) gives \(k\mid n\). If \(n=1\), then \(N\) is cyclic generated by \(u\) and colours 0 and 1 alone give a cycle, including the parallel case.

If \(\epsilon=-1\), applying \(A_0\) to the second relation gives \(d\mid t^2-1\). Together with (2) this implies \(t\equiv 2\bmod d\) and \(d\mid3\).

For later use \(B(z)=z\) by the determinant, and \(A_0(z)=z^\epsilon\). Write \(u^m=z^p,v^m=z^q\). Then \(q=-p\) by \(B\), and \(p=q-p+\binom m2\) by taking \((vu^{-1})^m\) (the sign of the binomial term is immaterial modulo \(k\)). For \(\epsilon=1\), \(A_0\) inverts \(u\) and fixes \(z\), so \(2p=0\). For \(\epsilon=-1\) it takes \(u\) to \(v^{-1}\) and inverts \(z\), so \(p=q\) and again \(2p=0\). All exponent equalities here are modulo \(k\). Hence
\[
                       u^m=v^m=z^{\binom m2}.                         \tag{3}
\]

\subsection{Odd \(n\). A spanning boundary}\label{C:odd-n.-a-spanning-boundary}

Assume \(n=2f+1\ge3\). Work first with the graph on two copies of \(D\). Its hexagon at \(a\in D\) starts at white \(a\) and takes colours \(012012\). The white vertices are \(a,a-x,a-x+y\) and the black ones \(a,a-x+y,a+y\). Thus the face indices adjacent by an edge differ by
\[
                         \pm x,\ \pm y,\ \pm(x-y).
\]
In fact the three indices incident with a white \(a\) are \(a,a+x,a+x-y\) and at a black \(a\) they are \(a,a+x-y,a-y\). Each pair at a vertex shares an edge, each edge is in two hexagons with opposite traversals, and each face has six different neighbours, as can also be checked modulo the square \(n\) by \(n\). There is a natural projection sending \(x,y\) to the unit steps of that square by the relations in \S\ref{C:coordinates-and-the-effect-of-symmetry}.

An induced tree of \(s\) faces has a simple boundary of length \(4s+2\). Add the faces parent first. Each new face meets the earlier ones in just its edge to its parent, since any vertex meeting would also give an edge meeting. Replace that edge by five edges. In particular all vertices used remain on the boundary.

We will take \(s=(n^2d-1)/2\). The boundary is then Hamiltonian downstairs. Its product in \(N\), using colours \(1,u,v\) for labels and inverses backwards, is \(z^{-s}\) in the face orientation. Indeed one hexagon gives \(u^{-1}vuv^{-1}=z^{-1}\). A cyclic change of the start conjugates the product and leaves this central element unchanged. Replacing an edge by the five-edge detour therefore multiplies the product by \(z^{-1}\). As \(2s=n^2d-1\) and \(k\mid n\), the product generates \(\langle z\rangle\). Repeating the boundary \(k\) times gives a single Hamilton cycle in \(X\), since the lifts of each position differ successively by this generator.

\subsubsection{The first tree}\label{C:the-first-tree}

Use integer coordinates on face indices with \((i,j)\) meaning \(ix+jy\). In rows \(0\le j<n\) take the interval starting at \(a_j\) of length \(l_j=f+(j\bmod 2)\), where \(a_0=0\) and for \(0\le j<2f\)
\[
 a_{j+1}=a_j+l_j-
 \begin{cases}
 1&j<f,\\
 n&j\ge f.
 \end{cases}
\]
Call the set \(T\). Modulo the square, each row is an induced path. The next row has complementary length. Its start either equals the last site of the old row, or puts its last site one before the old start. Since upward steps are \((0,1),(-1,1)\), there is exactly one joining edge in either case, with these very integer representatives. The first \(2f\) lengths sum to \(fn\), so \(a_{2f}=-f\). The last row \([-f,-1]\) has no upward edge to \([0,f-1]\) modulo \(n\). Thus \(T\) gives an induced tree of \((n^2-1)/2\) faces.

The \(d\) translates \(T+i n x\) in \(D\), \(i\in\mathbb Z/d\), are disjoint with no edges between them. They exhaust the inverse image of the square tree and each square adjacency already occurs inside each copy. Consider the additional face at \(P=(f,n-1)\). Its neighbours in the translates are in precisely the copies
\[
                              0,\quad 1,\quad t.
\]
Indeed the row below starts at 0 and ends at \(f\) (by the final recurrence), giving \((f,n-2)\), the right neighbour \((f+1,n-1)\) is the translate of \((-f,n-1)\) by \(nx\), and \((f-1,n)\) is the translate of \((f-1,0)\) by \(ny=ntx\). The other three sites are absent. The translates of \(P\) have no edges to one another by projection. For \(d=1\) we are already done.

\subsubsection{Joining triples}\label{C:joining-triples}

For \(d>1\) we need \((d-1)/2\) triples \(\{i,i+1,i+t\}\) on \(\mathbb Z/d\) whose incidence graph on these triples and all \(d\) sites is a tree. Here is a linear algebra proof.

With \(e_i\) the coordinate vectors over \(\mathbb C\), set \(a_i=e_{i+1}-e_i\), \(b_i=e_{i+t}-e_i\). The skew matrix
\[
                    K=\sum_i (a_i b_i^{\mathsf T}-b_i a_i^{\mathsf T})
\]
has rank \(d-1\). On \((\lambda^j)_j\) for each \(d\)-th root of unity \(\lambda\) its eigenvalue is
\[
 (\lambda^{-1}-1)(\lambda^t-1)-(\lambda^{-t}-1)(\lambda-1)
 =(\lambda-1)(\lambda^t-1)(\lambda^{-t}-\lambda^{-1}).
\]
Only \(\lambda=1\) gives zero by (2), and these vectors are a basis by Vandermonde.

Thus \(\big(\sum_i a_i\wedge b_i\big)^{(d-1)/2}\ne0\). To see the rank criterion, a skew form can be put into independent two-dimensional blocks by picking two vectors with nonzero pairing and continuing on their common orthogonal complement. In the resulting dual basis its exterior power at half the rank has the factorial times the product of the nonzero block entries as a coefficient. Apply this to the bivector as a form on the dual space. Expanding the power, some \((d-1)/2\) distinct indices give \(d-1\) independent difference vectors. Their edges \((i,i+1),(i,i+t)\) connect the \(d\) sites, since otherwise all differences sum to zero on each component separately, giving dimension at most \(d-2\). Replacing the two edges for each index by the star through its triple node preserves connectivity and gives exactly one fewer edge than vertices. This proves the tree assertion.

Add the faces \(P+i n x\) at these indices. Contracting the original trees gives exactly this incidence tree, hence the selected faces induce a tree. The total size is \(d(n^2-1)/2+(d-1)/2=s\), completing the odd case.

\subsection{Even \(n\). A partition into cycles}\label{C:even-n.-a-partition-into-cycles}

We now work directly in \(N\). Define
\[
 g=\gcd(d,2t-1)\in\{1,3\},\quad w=gn,\quad h=w/2,\quad
 r=u v^{-2} z^h,\quad Q=u^h,\quad H=z^h .
\]
Indeed \(4(t^2-t+1)=(2t-1)^2+3\). As \(d,g\) are odd, \(H=z^{n/2}=z^{m/2}\) has order at most two. Equation (3) gives \(u^m=v^m=H\).

Map \(N\) to \(\mathbb Z/w\) by \(\phi(u)=2,\phi(v)=1\). Its kernel is
\[
                  L=\langle r,z\rangle,\qquad |\bar r|=r_0=m/g
                  \quad\text{in } D.
\]
In fact the relations of \(D\) after imposing \(x=2y\) give order \(\gcd(2m,n(1-2t))=w\) on \(y\), which proves both claims by taking the quotient by \(\bar r=x-2y\). In particular \(L\) is abelian. Put \(R=|r|\). We will need
\[
                 H,\ Q\in\langle r\rangle,\qquad
                 R\in\{r_0,2r_0,3r_0,6r_0\}.                        \tag{4}
\]

First,
\[
                       r^i=u^i v^{-2i} z^{hi+i(i-1)}.
\]
Consequently \(r^m=H\), since \(k\mid n\), and \(R\mid 2m\) is a multiple of \(r_0\). To check \(Q\), let \(c=v^n u^{-nt}\in\langle z\rangle\). Then \(c^d=H^{1-t}\). If \(\epsilon=1\), \(A_0\) fixes \(c\) and takes it to its inverse as the factors commute. Thus \(c=c^d\in\langle H\rangle\). If \(\epsilon=-1\) and \(d=1\) the same containment follows directly. In the remaining case \(d=3,t=2,g=3\), and
\[
                   r^n=u^{n(1-2t)} c^{-2}=H^{-1}c^{-2}.
\]
Hence \(c^2,c^3\in\langle r\rangle\) and so \(c\in\langle r\rangle\) in all cases.

Since \(Q\in L\), choose \(I\) with \(\bar Q=I\bar r\). Modulo \(n\) on both coordinates this forces \(I\equiv h\bmod n\). Thus \(n\mid2I\), and \(z^{hI+I(I-1)}\) belongs to \(\langle H\rangle\) as \(n/2\mid I\). Replacing \(v^{-2I}\) by \(u^{-2It}c^{-2I/n}\), the remaining power of \(u\) in \(r^I Q^{-1}\) has exponent divisible by \(m\) by equality in \(D\). This proves (4).

Use residues \(0\le E,J<R\) with \(r^E=H,r^J=Q\). Then
\[
 E=0\text{ or }R/2,\qquad n\mid E,\qquad J\equiv n/2\pmod n.
\]
Indeed \(r_0\mid E\) and \(n\mid r_0\). The residue \(J'=(E-J)\bmod R\) also satisfies \(J'\equiv n/2\bmod n\).

Now use the colour word
\[
                   W=(01)^{h-1}\,02\,(10)^{h-1}\,12 .                \tag{5}
\]
A digit denotes one edge. From white identity its two halves end at white \(B_*=u^{1-h}v^{-1}\) and white \(B_*u^h v^{-1}=r\), respectively. At the white positions of the first half the group labels are \(u^{-l}\) and the corresponding following black labels are identical, \(0\le l<h\). The second half has labels \(B_*u^l\) and \(B_*u^{l+1}\), respectively. The first half on each side thus covers the even residues under \(\phi\) and the second half the odd ones, once each. Translating the positions by all elements of \(L\) on the left therefore partitions the vertices, omitting the final repeated position of the word.

Following \(W\) repeatedly gives disjoint cycles of length \(2wR\), one for each coset of \(\langle r\rangle\) in \(L\). Call them sheets. Since \(L=\langle r,z\rangle\), take representatives \(1,z,\ldots,z^{s-1}\) with \(s=[L:\langle r\rangle]\). If \(s=1\) we are done. In particular when \(n=2\), \(k\mid2\) and \(H=z\) if \(k=2\), so \(s=1\). Henceforth \(n\ge4\) and \(w\ge4\).

\subsection{Chords and a switch between successive sheets}\label{C:chords-and-a-switch-between-successive-sheets}

Number positions modulo \(2wR\) starting at 0 on each sheet. A half starts at \(x=iw\) for an integer \(i\). Put
\[
 \sigma_i=(-1)^i,\qquad J_i=
 \begin{cases} J&i\text{ even},\\ J'&i\text{ odd},\end{cases}
 \qquad p_i=2wJ_i+w-1,\qquad e=2wE.
\]
Here \(2e=0\) modulo the sheet length. Temporarily one may label a sheet by any integer \(a\) using starting element \(z^a\), without reducing the index. We only use the following formulas with both sheets in the chosen list.

Two chord formulas suffice. Write \((a,x)\) for sheet and position.
\[
 \begin{aligned}
 (a,x)&\sim(a,x+p_i),\\
 (a,x+2w-2+e)&\sim(a-\sigma_i,x+1).
 \end{aligned}\tag{6}
\]
For the first, suppress the common left multiplier \(z^a r^{\lfloor i/2\rfloor}\). At an even half start the unused colour is 1, and the target black label is \(Q u^{1-h}=u\). At an odd half start the unused colour is 0, and the target is \(H Q^{-1} B_* u^h=B_*\), using \(Q^{-1}B_*Q=B_* z^{-h}\). For the second formula the new edge uses colour 2. At an even half start the white vertex two places before the next full word, shifted by \(e\), has label \(H r v u^{-1}\), by reversing the final two edges \texttt{12}. At an odd start the corresponding label is \(H r B_* v\) by reversing \texttt{02}. Multiplication by \(v\) gives respectively
\[
                  H r v u^{-1}v=z^{-1},\qquad
                  H r B_* v^2=z B_*u .
\]
The second identity uses \(r B_*=B_* r z^{1-2h}=B_* r z\). These are the claimed following black vertices on the indicated sheets. This proves (6).

We may suppose \(J\le J'\). Otherwise move the origin on every sheet forward \(w\) positions and reverse the list of sheets. In (6) the two \(J_i\) then exchange places and the sign change in \(\sigma_i\) is cancelled by reversing the list. We use \(J,J'\) for the resulting ordered residues.

On successive sheets numbered locally 0 and 1 choose any integer \(i\). Set \(a=i\bmod 2\), \(b=1-a\), \(p=p_i\). In the following list add \(iw\) to \textbf{every} position. Each row gives a chord to insert.
\[
\begin{array}{cc}
(a,0)&(a,p)\\
(a,p-1)&(b,p-2w+2+e)\\
(b,p-2w+1+e)&(b,-1)\\
(b,0)&(b,p)\\
(b,p+1)&(b,2w-1+e)\\
(b,2w-2+e)&(a,1)
\end{array}                                                        \tag{7}
\]
Remove the sheet edge from the right end of each row to the left end of the next, cyclically. These are consecutive positions. Rows 1 and 4 are the first formula of (6). Rows 3 and 5 use it at the opposite parity, since \(p_i+p_{i+1}\equiv e+2w-2\). Row 6 uses the second formula with starting sheet \(b\), as \(b-\sigma_i=a\). For row 2 use that formula at half start \(iw+p-2w+1+e\) on sheet \(a\), of opposite parity, using \(2e=0\). Thus the list is an alternating switch whenever the ends are distinct. There are precisely two edges between sheets, in rows 2 and 6.

\subsection{Verifying that the switches give one cycle}\label{C:verifying-that-the-switches-give-one-cycle}

Here is the finite combinatorial lemma used in the proof. It refers only to the position lists (7).

\textbf{Lemma.} Write the ordered parameters in one of the following forms, \(j\ge2\), \(u_0\ge0\), both integers. The symbol \(u_0\) is a numerical parameter unrelated to the generator.
\[
\begin{array}{c|ccc}
 \text{kind}&R&E&J\\\hline
 0&2(j+u_0)&0&j\\
 1&4(j+u_0)&R/2&j\\
 2&4(j+u_0)&R/2&R/2+j
\end{array}                                                        \tag{8}
\]
Exclude \((j,u_0)=(2,0),(2,1)\) in all kinds and \((3,0)\) in kind 0. For every other row and every \(w\ge4\) there is a tuple \(T\) of two or three indices and an even shift \(l\) such that on \textbf{any} \(s\ge2\) sheets the following works. Between sheets \(b,b+1\) for \(0\le b<s-1\) apply (7) for indices \(T+bl\) (translate every entry). All ends are distinct on each sheet and the resulting graph is one cycle.

These kinds cover our parameters. For \(E=0\) use \(J\le R/2\). Otherwise \(E=R/2\) is a multiple of even \(n\). If \(J<E\), then \(J\le E/2\), and if \(J>E\), then \(J-E\le E/2\), by \(J\le J'\). We never have \(J=E\) and \(j\ge n/2\) by the congruences in \S\ref{C:even-n.-a-partition-into-cycles}.

\subsubsection{Proof of the lemma by finite certificates}\label{C:proof-of-the-lemma-by-finite-certificates}

The algorithms and all candidate tuples are in \texttt{verify/r3/verify.py}. The details below specify why the computation suffices. In particular both \(s\) and the arithmetic parameters are unbounded.

\textbf{Pairing calculation.} Write \(L_0\) for the list of switches at \(T\) and \(L_1\) for the list at \(T+l\). On each interface number the edges crossing it in tuple order and, within each switch, row 2 before row 6. When processing sheets from left to right retain the matching \(M\) of these ports by paths through the part already processed. A closed component before the final sheet is failure.

For one sheet take the removed edge ends on it, ordered by increasing residue. Require that no end occurs twice. Pair consecutive ends around the circle whenever the intervening arc is retained, which means the pair is not a removed edge. There are at least four ends. These arcs account for all vertices of the sheet. The other matching consists of the inserted chords on this sheet, with a chord going off the sheet represented by its local end joined to a port. Pair the incoming ports by the given matching. Trace from every unused outgoing port, alternating the two matchings. The result must pair all outgoing ports without leaving any closed circuit. On the last sheet instead trace one closed circuit and require it to exhaust the ends and incoming ports. This is \texttt{trace}, where negative integers encode ports.

For a candidate the three required tests (\texttt{good}) are

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  With no incoming switches and outgoing \(L_0\), obtain a matching \(M\).
\item
  With incoming \(L_0\) paired by \(M\) and outgoing \(L_1\), obtain exactly \(M\) again.
\item
  With incoming \(L_0\) paired by \(M\) and no outgoing switches, obtain one circuit.
\end{enumerate}

The second test applies at each interior sheet by rotation by a multiple of \(lw\), because \(l\) is even. Similarly the third applies at any last sheet. Induction proves the claim for all \(s\), including \(s=2\) when the interior step is unused.

\textbf{Candidate list.} Here are the options tried in \texttt{options}, with each line giving \(T\) and the allowed \(l\). A successful one suffices on each domain.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Kind & \(T\) & \(l\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \((0,1,R-2)\) & \(R-4\) \\
0 & \((0,1)\) & \(8,\ 2J+2\) \\
1 & \((0,1,2J-1)\) & \(-2\) \\
1 & \((0,1,R+4J+3)\) or \((0,1,R-2J+3)\) & \(R-4,\ R,\ 6J-R,\ 6J-R+2\) \\
1 & \((0,2,2J)\) & \(R+2J,\ 2J+2\) \\
2 & \((0,1,3)\) or \((0,1,R+6)\) & \(R,\ 4j+2,\ 4j,\ 14\) \\
\end{longtable}
}

\textbf{Reduction to finite domains.} Every end in (7) is of the form \(Aw+\delta\) with \(\delta\in\{-2,-1,0,1\}\). For \(w\ge4\) the order and coincidences modulo \(2wR\) are independent of \(w\) by ordering the blocks \([Aw-2,Aw+1]\) cyclically, including the split at 0. So set \(w=4\). For fixed kind and option the parities of the indices are constant. In the odd case of \(J_i\) use \(E-J\) without modular reduction. Each raw position \(X\) is now affine in \((j,u_0)\), as is the circumference \(P=8R\).

Use coordinates \((j-2,u_0)\) in the nonnegative quadrant. Sort all primitive rays \((a,b)\) with \(0\le a,b\le8\) by \(b/(a+b)\). Check that each pair of consecutive rays \(v_1,v_2\) has determinant 1. The axes occur, so every lattice point is \(xv_1+yv_2\) with nonnegative \textbf{integer} \(x,y\) in some such sector, by the integral inverse matrix. In each sector use all bases \(0\le x,y\le12\). A coordinate equal to 12 permits any further nonnegative integer increment on its ray. All others stay fixed. This covers the quadrant. The excluded points are tested to have no increment rays in every occurrence.

At a base take each of the three end lists (first sheet, interior, last). For each end fix the integer \(q_X=\lfloor X/P\rfloor\) at that base. Sort by \(X-q_XP\) and require strict distinctness. For each permitted ray evaluate the increases
\[
                  D_X=\Delta X-q_X\Delta P
\]
by taking one step. Require them to be nondecreasing in this same order, with first at least zero and last at most \(\Delta P\). By affinity, throughout this domain the representatives stay in \([0,P)\) and every ordered gap stays positive. This test is \texttt{stable}. The pairing calculation depends only on that order and the listed removed pairs and chords, so the base success proves the whole domain. Every domain must have an option passing both tests.

The outputs of \texttt{verify\_families}, with counts indexed by number of increment rays, are

\begin{verbatim}
kind 0 domains [(0, 6290), (1, 1056), (2, 44)] bad 0 []
kind 1 domains [(0, 6291), (1, 1056), (2, 44)] bad 0 []
kind 2 domains [(0, 6291), (1, 1056), (2, 44)] bad 0 []
\end{verbatim}

Domains on common boundaries can be counted more than once. This proves the lemma. \(\square\)

\subsection{The excluded small parameters}\label{C:the-excluded-small-parameters}

Recall that \(n\) is even, \(n\ge4\), \(n\mid R\), \(n\mid E\) and \(j\equiv n/2\bmod n\). In kind 0 the exceptions have \(R=4,6\) and in kinds 1 and 2 they have \(E=4,6\). Thus \(n=4\) or \(6\), respectively, and the cases with \(j=2\) and the relevant divisor 6 are impossible. In kind 0 we have \(R=n\). In kinds 1 and 2 the remaining exceptions have \(R=2n\). Since \(r_0=n(d/g)\) divides \(R\) and \(d/g\) is odd, \(d=g\) and \(d=1\) or 3.

When \(n=4\), \(k\mid4\) and we only need \(k=2,4\) since \(k=1\) gives one sheet. When \(n=6\) only kind 0 remains, so \(H=1\), \(k\mid3\), and we only need \(k=3\). If \(d=1\), then \(t=0\) and \(v^n=H\). If \(d=3\), then \(t=2\). For \(n=4\) we have \(c^3=H^{-1}\) and \(k\mid4\), giving \(c=H\). For \(n=6\) we have \(r^n=1=H^{-1}c^{-2}\) and \(k=3\), again \(c=H\). Thus in these six cases the full reduction rules are
\[
          v^n=u^{nt}H,\quad u^m=H,\quad H=z^{m/2},\quad z^k=1 .
\]

\texttt{verify/r3/small.txt} gives one word per case in the output order below. \texttt{verify/r3/small.py} constructs vertices on each side in normal form \(v^j u^i z^l\), \(0\le i<m,0\le j<n,0\le l<k\), unique by projection to \(D\) and the order of \(z\). The white-to-black steps have triples \((i,j,l),(i+1,j,l),(i,j+1,l+i)\) before reduction. Reducing \(j\) by \(n\) adds \(nt\) to \(i\) and \(m/2\) to \(l\) since \(u^{nt}\) is central. Reducing \(i\) by \(m\) adds \(m/2\) to \(l\). Use the inverse edges from black. Starting at white identity, check a new vertex before every digit, return to the start, and check the full vertex count. The outputs are \(n,k,d,|X|\).

\begin{verbatim}
small 4 2 1 64
small 4 2 3 192
small 4 4 1 128
small 4 4 3 384
small 6 3 1 216
small 6 3 3 648
\end{verbatim}

The words were found using a CP-SAT circuit constraint. The proof uses only the words and their direct checks. This finishes the even case and, by expansion of the triangles, the theorem. \(\square\)

\subsection{Infinite examples and scope}\label{C:infinite-examples-and-scope}

For an explicit source take \(F=\langle a,b\mid a^2=b^3=1\rangle\) and its abelianisation kernel \(K\), of index six. The elements \(u,v\) of \S\ref{C:coordinates-and-the-effect-of-symmetry} with \(\epsilon=1\) freely generate \(K\). Here are details to avoid needing a subgroup theorem.

The contracted graph for \(F\) is a tree. Indeed a non-backtracking closed path starting at the identity triangle would give
\[
 b^{i_1}a b^{i_2}a\cdots b^{i_l}a\in\langle b\rangle,\qquad l>0,
\]
with all intermediate powers \(b^{i_j}\), \(j\ge2\), nonidentity. This contradicts reduction in the free product. For the normal form fact, left multiplication by each factor acts on alternating lists of nonidentity factor elements by prepending and combining at the first position, dropping an identity. These actions satisfy the defining relations, and a reduced list word sends the empty list to that list. Connectivity is automatic. As in \S\ref{C:coordinates-and-the-effect-of-symmetry} the vertices are two copies of \(K\) with edge colours \(1,u,v\), so \(u,v\) generate \(K\). Contract all colour-0 edges (label 1) in the tree. This gives the tree on \(K\) with directed positive edges from \(g\) to \(gu,gv\). A freely reduced relation would give a non-backtracking closed walk there, proving freeness.

For any integer \(q\ge3\) quotient \(F\) by the characteristic subgroup of \(K\) generated by \([K',K]\) and all \(q\)-th powers in \(K\). It is normal in \(F\). The image \(N\) of \(K\) is class at most two, generated by \(u,v\) of exponent dividing \(q\), with \(z\) of order dividing
\[
              k_q=\gcd(q,\tbinom q2)
              =\begin{cases}q&q\text{ odd},\\q/2&q\text{ even}.\end{cases}
\]
The binomial restriction follows by expanding \((uv)^q\). Hence \(|N|\le q^2 k_q\). Equality holds since the triples modulo \((q,q,k_q)\) with product
\[
 (i,j,l)(i',j',l')=(i+i',j+j',l+l'+ij')
\]
give a quotient of \(K\) satisfying these relations. Indeed the extra term is bilinear so the law is associative, the origin is identity, inverses are \((-i,-j,-l+ij)\), and the first two coordinate units generate via their commutator. The \(q\)-th power is trivial by the binomial formula and the last coordinate is central. Freeness supplies the map.

Thus we get groups of order \(6q^2 k_q\), still with \(a,b\) of orders 2 and 3 by projection to \(C_6\). Here \(G'=N\) and \(|G''|=k_q\). For \(k_q>4\) there cannot be an abelian kernel of a quotient onto \(A_4\), since the image of \(G'\) would lie in the Klein four group, forcing \(u^2,v^2\) into the kernel although their commutator is \(z^4\ne1\). These groups are solvable, hence also outside the hypotheses of Theorem~\ref{thm:B}.

\section{Odd order and class three: proof of Theorem~\ref{thm:D}}\label{sec:D}

The proof refines the odd case of \S\ref{C:odd-n.-a-spanning-boundary}: the spanning tree of faces is cut at a
branch face, and the three resulting boundary cycles are lifted separately and joined by switches at the lifts of the
missing face.

\subsection{The graph and the face increments}\label{D:the-graph-and-the-face-increments}

By Lemma~\ref{lem:contract} it suffices to find a Hamilton cycle in the contracted graph $X$.

In the quotient of order six the two generators retain their orders, and the subgroup of order three is normal. Write \(aba=b^\epsilon\) there, with \(\epsilon=\pm1\). The vertices of \(X\) are white \(g\langle b\rangle\) and black \(ga\langle b\rangle\) for \(g\in N\). These labels are exhaustive and distinct by the quotient. From white \(g\) the neighbours are black \(gt_i\), where
\[
 t_i=b^i a b^{-\epsilon i}a,\qquad (t_0,t_1,t_2)=(1,u,v).
\]
Indeed \(gt_i a\langle b\rangle=gb^i a\langle b\rangle\). Call \(i\) the colour. Connectivity gives \(N=\langle u,v\rangle\). Conjugation \(B\) by \(b\) takes \(u\) to \(vu^{-1}\) and \(v\) to \(u^{-1}\) by multiplication.

Let \(D=N/N'\) be additive with generators \(x,y\) from \(u,v\). The three elements \(x,y,y-x\) have the same order \(m\) by \(B\). Put \(n=[D:\langle x\rangle]\). Then \(n\mid m\) and \(ny=sx\) where \(m\mid (m/n)s\), so \(n\mid s\). The full relations are
\[
      mx=0,\qquad ny=ntx,\qquad d_0=m/n,\qquad 0\le t<d_0 .
\]
They give at most \(mn\) elements, the actual order. Applying \(B\) to the second gives \(d_0\mid t^2-t+1\). If \(n=1\) and \(N\) is abelian then \(u\) generates \(N\) and colours 0 and 1 give a spanning cycle.

Use the bipartite graph \(Y\) on two copies of \(D\) with colour steps \(0,x,y\). A face at \(q\) starts at white \(q\) and takes colours \(012012\). Its white vertices are \(q,q-x,q-x+y\) and its black ones \(q,q-x+y,q+y\). For \(n\ge3\) these are six distinct vertices. The faces meeting it along edges have indices differing by
\[
                      \pm x,\quad \pm y,\quad \pm(x-y).
\]
Indeed the face indices at white \(q\) are \(q,q+x,q+x-y\), and at black \(q\) they are \(q,q+x-y,q-y\). Each pair at a vertex shares an edge, with opposite traversals, and the six neighbours are distinct by reduction modulo \(n\) in both coordinates.

Put \(C=[N',N]\le Z(N)\) and \(F=u^{-1}vuv^{-1}\), the face word. Its normal closure is \(N'\) since killing it makes \(u,v\) commute. Thus \(N'=\langle F,C\rangle\) is abelian. Use addition within \(N'\). Define
\[
     H(q)=gFg^{-1}-F\in C\qquad(gN'=q).
\]
This is well-defined by commutativity in \(N'\) and additive by centrality of \(C\). Its image is all of \(C\) since the conjugates of \(F\) generate \(N'\) and \(C\) is generated by their commutators with \(N\). Put \(k=|N'/C|\), the order of \(F\) modulo \(C\). In the class-two group \(N/C\), commuting \(v^nu^{-nt}\in N'\) with \(u\) gives \(k\mid n\) by centrality of commutators there. Also \(kH=0\) since \(kF\) is central. Hence \(n=1\) forces \(N'=1\), settling that case. If \(N'\ne1\) then \(k>1\) by the same argument, so \(p\mid n\).

Let
\[
             A=N'/\langle F\rangle,\qquad \eta:D\longrightarrow A
             \quad\text{be }H\text{ followed by projection}.
\]
This map is onto. The kernel of \(\eta\) is \(B\)-invariant. In fact \(B(F)-F\in C\) since in class two the commutator transforms by the determinant, here \(1\) (expand using bilinearity). Thus \(BH(q)=H(Bq)\), and \(B\) fixes \(kF\) since \(kC=0\). Now \(C\cap\langle F\rangle=\langle kF\rangle\), proving the assertion. We need only this induced action on \(C/\langle kF\rangle\cong A\).

To see the increments in the cover \(X\to Y\), choose representatives \(g_q\) of \(q\) for both colours of vertex (white and black). Write a lifted label as \(e g_q\) with \(e\in N'\). An oriented edge downstairs of group step \(s\) from \(q\) to \(q'\) adds \(g_q s g_{q'}^{-1}\in N'\) to \(e\), using inverses on black-to-white steps. Reversal negates this increment. The oriented face at \(q\) therefore has increment \(F+H(q)\). Translating all face indices so that a chosen branch is \(0\) is legitimate since translation downstairs lifts to left multiplication in \(N\).

\subsection{How a branch joins the cycles}\label{D:how-a-branch-joins-the-cycles}

A set of \(s\) faces inducing a tree in the face adjacency graph has simple boundary of length \(4s+2\). Add faces parent first. Each meets the earlier faces only in the edge to its parent, since even a common vertex forces edge adjacency. Replace this edge by the other five. All vertices remain on the boundary. Its oriented increment is the sum of the face increments by cancellation of shared edges.

Suppose we have such a tree of \(s=(|D|-1)/2\) faces, hence spanning by the length formula. Suppose the branch at 0 has three neighbours. They use alternating edges of its hexagon since consecutive neighbours would be adjacent. Removing the branch leaves three trees \(R_0,R_1,R_2\), with vertex-disjoint boundaries. These cycles cover all \(2|D|\) vertices, including the six branch vertices on the three shared edges. Their directions follow the face orientations, and each shared edge is used opposite the branch orientation. Write
\[
     M_i=\sum_{q\in R_i}q,\qquad h_i=|R_i| F+H(M_i),\qquad a_i=\eta(M_i).
\]
In the remainder of the proof we arrange that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  any two \(a_i\) generate \(A\),
\item
  each \(a_i\) has order equal to the exponent \(l\) of \(A\) (take \(l=1\) for the trivial group).
\end{enumerate}

\textbf{Joining lemma.} These conditions suffice for the theorem.

First reduce the edge increments modulo \(\langle F\rangle\). This gives the intermediate graph with fibre \(A\). The branch hexagon has zero increment there, so its lifts are disjoint hexagons indexed by \(q\in A\) using the fibre label at one fixed vertex. Transport labels around the hexagon to use this same indexing at each of its vertices. Each arm cycle lifts to cycles indexed by cosets of \(\langle a_i\rangle\) in \(A\). The cycle meeting the shared edge of hexagon \(q\) has index \(q+\langle a_i\rangle\), since traversing the arm changes the label by \(a_i\).

At one hexagon one may remove the three shared edges and insert the three alternate edges, directed as on the branch face. This preserves one incoming and one outgoing edge at every vertex. It cyclically permutes the three outgoing continuations after the cuts. In particular if the three edges currently lie in distinct cycles it joins them into one. The increment change in \(N'\) is exactly \(F\), since the negative of the removed directed edges together with the inserted ones is the oriented branch. Different hexagons have disjoint vertices.

There are \(w=|A|/l\) cycles of each family. Each quotient by one step is cyclic of order \(w\), generated by either other step, and \(w\mid l\). Identify the three quotient maps with maps to \(\mathbb Z/w\). The first two together map onto \((\mathbb Z/w)^2\) by evaluating on \(a_0,a_1\). By scaling coordinates we can label the three indices at each hexagon by
\[
                              X,\quad Y,\quad X+Y .
\]
Indeed scale the first map to agree with the third on \(a_1\) and the second to agree with the third on \(a_0\). Both scalings are by units, and the sum then agrees on generators. The same argument covers \(w=1\).

Write \(w=2j+1\). Choose one hexagon for each of the following pairs \((X,Y)\), in the listed groups.
\[
 (0,i)\ (0\le i\le j),\qquad
 (-i,j+i)\ (1\le i\le j),\qquad
 (i,j)\ (1\le i\le j).
\]
The first group joins the cycle indexed by \(X=0\) to the first \(j+1\) cycles in each of the other families, two new cycles at a time. The second uses the already joined third index \(j\) and new first and second indices. The third uses the already joined second index \(j\) and new first and third indices. Thus each switch joins three distinct current cycles, giving one directed spanning cycle with \(J=(3w-1)/2\) switches.

Its total increment in \(N'\) lies in \(\langle F\rangle\) since it closes in the intermediate graph. Before the switches each directed edge of the three base cycles occurred \(|A|\) times. The sum of increments was therefore \(|A|(h_0+h_1+h_2)\). Consequently the increment modulo \(C\) is
\[
                \big[|A|(s-1)+J\big] F\pmod C.                 \tag{1}
\]
If \(N'=1\) we are done already. Otherwise \(p\mid n\). For \(A=1\) the coefficient is \(s\equiv-1/2\pmod p\). For \(A\ne1\) it is \(J\) modulo \(p\), which is \(1\) when \(w=1\) and \(-1/2\) otherwise since \(w\) is a \(p\)-power. Thus the increment generates the cyclic \(p\)-group \(\langle F\rangle\) since its image generates the nontrivial quotient of order \(k\). Repeating the cycle \(|F|\) times visits every lift of each position exactly once and closes. This proves the lemma.

For \(N'=1\) we can also simply use the original tree boundary. The construction below includes such a tree.

\subsection{Trees in a skew quotient}\label{D:trees-in-a-skew-quotient}

Use coordinates \((i,j)=ix+jy\) in \(D\). In the nonabelian case take \(c=3\) if \(p=3\) and \(3\mid d_0\), and \(c=1\) otherwise. For abelian \(N\) take \(c=1\). Put
\[
 M=cn,\quad d=d_0/c,\quad h=(M-1)/2,\quad f=(n-1)/2,\quad
 \tau=(t+(c-1)/2)/c .
\]
For \(c=3\) the root condition on \(t\) gives \(t\equiv2\pmod3\), so \(\tau\) is integral. In both cases \(d\mid c\tau^2-c\tau+1\) by substitution, so \(\tau,\tau-1\) are units modulo \(d\) when \(d>1\). Also every prime divisor of \(d_0\) other than 3 is \(1\bmod 3\), because \(-t\) is a nontrivial cube root of 1 modulo such a prime. And \(9\nmid d_0\) since substituting \(t=2+3z\) gives \(t^2-t+1\equiv3\pmod9\). Thus \textbf{if \(p=3\) then \(d\equiv1\pmod3\)}.

\subsubsection{Row intervals}\label{D:row-intervals}

Use parameters \(r=0\) or \(1\) and \(e\ge0\). We use \(0\le e\le f-1\) for \(r=0\), and \(e=0\), \(n\ge13\) for \(r=1\). When \(c=3\) use only \(r=e=0\). Define \(T\) by intervals of integer first coordinates, including both ends.
\[
\begin{array}{c|c|c}
 \text{row}&\text{start}&\text{length}\\ \hline
 2i,\quad 0\le i\le f&-i&h\\
 2i+1,\quad 0\le i<f&-i+h-1&h+1
\end{array}
\]
For \(1\le i\le e\) replace the odd-row start by \(-i-h-1\). Call such a row changed. We use this modification only with \(c=1\).

First pass to the quotient of \(D\) by \(\langle Mx\rangle\). Each row there is a cycle of length \(M\) in the face adjacency graph. Each interval induces a path. Between rows, upward steps are \((0,1),(-1,1)\). The two consecutive lengths sum to \(M\). Either the upper start is the lower end, or the upper end is one before the lower start. In each case there is exactly one joining edge, with the given integer representatives. This follows by writing the lower interval as \([0,L-1]\), so its possible upper neighbours run from \(-1\) to \(L-1\). The upper interval starts at \(L-1\) or ends at \(-1\), and has length \(M-L\). The two choices are interchanged at a changed odd row. There is no join from the last row to the first. Indeed the interval \([-f,-f+h-1]\) shifted by \(nt\) starts at \(-h\bmod M\) since \(h-f+nt=M\tau\). The interval and its left shift both miss \([0,h-1]\). Hence \(T\) induces a tree with \((Mn-1)/2\) faces.

In \(D\) the \(d\) translates \(T_i=T+iMx\) for \(i\bmod d\) are disjoint trees with no edges between them. They fill the preimage of the tree just proved, and each projected adjacency has its unique lift from a given face already inside its own translate.

The branch in \(T\) is
\[
                         o=(h-1-r,2r+1).
\]
This is the left end of an unchanged odd row. The row below ends there in first coordinate, the row above ends one to its left, and it has a right neighbour. The three components after removing it are the lower rows \(L\), the upper rows \(U\), and the short arm \(S\) consisting of the other \(h\) faces of its row.

\subsubsection{Joining copies}\label{D:joining-copies}

For \(d=1\) no join is needed. For \(d>1\) take
\[
                   P=(M-f-1,n-1)
\]
when the last odd row is unchanged. It is absent from all the trees and has neighbours in them precisely in copies \(0,1,\tau\). Indeed the penultimate row runs from \(h-f\) to \(M-f-1\), giving the neighbour immediately below in copy 0. The right neighbour is the start of the final row in copy 1. On passing to row 0 the first coordinate becomes \(M-f-1+nt=h+M\tau\), so the upper-left neighbour is the end of row 0 in copy \(\tau\). The other three neighbours miss the intervals.

The only use with \(d>1\) of a changed last odd row in the first theorem is \(n=5,c=1,e=1\). There take \(P=(0,4)\). Rows 0, 3 and 4 are \([0,1],[-4,-2],[-2,-1]\). Its neighbours in the trees are \((-1,4),(1,3),(0,5)\) in copies \(0,1,t\) respectively. In either case the translates \(P+iMx\) are pairwise nonadjacent, by projection.

We require a set of \((d-1)/2\) triples \(\{i,i+1,i+\tau\}\) whose incidence graph with the \(d\) sites is a tree. We repeat the skew-matrix argument of \S\ref{C:joining-triples} in the form needed. On \(\mathbb C^d\) let \(a_i=e_{i+1}-e_i\), \(b_i=e_{i+\tau}-e_i\) in the standard basis. The matrix
\[
 K=\sum_i (a_i b_i^{\mathsf T}-b_i a_i^{\mathsf T})
\]
on \((\lambda^j)_j\), \(\lambda^d=1\), has eigenvalue
\[
 (\lambda^{-1}-1)(\lambda^\tau-1)-
 (\lambda^{-\tau}-1)(\lambda-1)
 =(\lambda-1)(\lambda^\tau-1)(\lambda^{-\tau}-\lambda^{-1}).
\]
It vanishes only at \(1\) by the two unit conditions. These vectors form a basis by the Vandermonde determinant, giving rank \(d-1\). Therefore the exterior power of \(\sum_i a_i\wedge b_i\) of degree \((d-1)/2\) is nonzero. Indeed, viewed as an alternating form on the dual, one splits off two-dimensional blocks by choosing a pair with nonzero pairing and restricting to their common orthogonal complement. There are \((d-1)/2\) nonzero blocks, and the indicated power contains their product times the factorial. On expanding in the original summands some \((d-1)/2\) distinct indices give \(d-1\) independent differences. Their edges connect all sites, since otherwise all differences sum to zero separately on at least two components. Replacing each pair of edges with the corresponding triple star gives a connected incidence graph with one fewer edge than vertices.

Add \(P+iMx\) for the selected indices. Contracting the \(T_i\) gives that incidence tree, so the selected faces induce a tree with
\[
                  d(Mn-1)/2+(d-1)/2=(mn-1)/2=s
\]
faces. This already proves the abelian case.

A leaf of the incidence tree must be a site. Use such a leaf copy for the branch \(o\) (translated with the copy). All other copies and all added faces then belong to just one of its arms after removing \(o\), provided the attachment avoids \(o\). For \(c=1\) we can specify the leaf's role in its unique triple. The affine permutation \(z\mapsto(t-1)z+1\) cycles \(0,1,t\) and maps every translated triple to another such triple. Apply a suitable power to the chosen incidence tree. Thus with unchanged last odd row we can attach through the final row (role 1, arm \(U\)) or the first row (role \(t\), arm \(L\)). For the special \(n=5\) changed case use role \(t\).

For \(c=3\) any leaf suffices. The three possible contacts in its own coordinates are in rows \(n-2,n-1,0\). The only possible coincidence with the branch row is \(n=3\) and role 0. Then the contact is the \textbf{right} endpoint of row 1, distinct from \(o\) since \(h\ge1\). It may be in \(S\), which is harmless as the correction below vanishes modulo 3.

\subsection{The moment calculation}\label{D:the-moment-calculation}

Assume \(N'\ne1\). All the following moment coordinates are computed modulo \(p\) since \(p\mid n\). Thus \(h=f=-1/2\) in this arithmetic. Translating a copy by \(Mx\) has no effect. Write \(z=4r+4\) and \(K_0=1+4e\). Relative to \(o\), the sums of positions in the three arms of \textbf{one copy}, multiplied by 8, are
\[
                 L=(1-z,z),\qquad U=(K_0,z-2),\qquad S=(-1,0).       \tag{2}
\]
Here and below arm letters in formulas denote these scaled moments.

For details, an unchanged pair of rows \(2i,2i+1\) has scaled sum \((-4,4)\). The two lengths sum to zero modulo \(p\), so the common starting offset drops out. The first-coordinate sum before scaling is
\[
 h(h-1)/2+(h+1)(h-1)+h(h+1)/2=-1/2,
\]
and the second is \(h+1=1/2\). A changed pair adds \(4\) to the scaled first coordinate since its odd row shifts by \(-2h=1\bmod p\). For \(L\) there are \(r\) unchanged pairs followed by a row of length \(h\) ending directly below \(o\), contributing \((-3,4)\). For \(S\) sum \(1\) through \(h\) to get the scaled \(-1\). The final even row starts relative to \(o\) at \((-f-h+1+r,2f-2r-1)\), giving scaled sum \((-5-4r,8+8r)\) by summing the interval. Adding all \(f\) pairs and this last row gives \((-3-4r+4e,6+8r)\). Subtracting \(L,S\) yields (2).

The arm receiving the rest of the tree gets an extra
\[
        (d-1)\big[L+U+S+4(P-o)\big]                                  \tag{3}
\]
since there are \(d-1\) additional copies and \((d-1)/2\) extra faces. For \(p=3\) this is zero. For the changed last odd row case below \(d\equiv1\pmod5\), so it too gives zero. Otherwise \(c=1\) and \(P-o=(1+r,-2-2r)\) modulo \(p\), making (3) equal to
\[
                          (d-1)(K_0,-2).
\]
Thus the two available lists, named by the arm receiving the extra contribution, are
\[
\begin{array}{c|ccc}
 & L&U&S\\ \hline
 U &(1-z,z)&(dK_0,z-2d)&(-1,0)\\
 L &(1-z+(d-1)K_0,z+2-2d)&(K_0,z-2)&(-1,0).
\end{array}                                                         \tag{4}
\]
If \(d=1\) either name denotes the same list. For \(p=3\) use the first list modulo 3 regardless of the contact.

\subsection{Choosing the rows}\label{D:choosing-the-rows}

It suffices that every two vectors in (4) have nonzero determinant modulo \(p\) and that each \((a,b)\) there satisfies
\[
                           a^2+ab+b^2\ne0\pmod p.                    \tag{5}
\]
Indeed \(A\) is a \(p\)-group generated by \(\eta(x),\eta(y)\). Two such vectors with unit determinant map to generators by inverting their matrix modulo the exponent of \(A\) (and 8 is a unit). This applies to the actual integral sums because their scaled coordinates reduce to the displayed ones. Also the determinant of \((a,b)\) and \(B(a,b)=(-a-b,a)\) is the left side of (5). Since \(B\) acts on \(A\) through \(\eta\), the corresponding arm step and its transform have equal order and together generate \(A\). Their common order is the exponent. This proves both requirements of \S\ref{D:how-a-branch-joins-the-cycles}.

Here are choices for small primes. Within a row the entries run over residues of \(d\) starting at 0. A code \(reU\) or \(reL\) gives the two row parameters followed by the list in (4).

\begin{verbatim}
 3    --  00U --
 5    00U 01U 00L 00U 00U
 7    00U 01U 01L 01U 00U 00U 01U
13    00L 10U 00L 10U 00L 02L 00L 00L 00L 00L 02L 00L 00L
\end{verbatim}

For 3 the other residues cannot occur. The table can be checked by direct substitution. Explicitly for \(L=(a,b),U=(g,j)\) the single test is
\[
              b j (a j-b g)(a^2+ab+b^2)(g^2+gj+j^2)\not\equiv0\pmod p.
\]
For example at \(p=13\), \(d\equiv3\), \(10U\) gives \((-7,8),(3,2)\) with determinant \(-38\) and norms \(57,19\). The functions \texttt{vectors}, \texttt{good} and \texttt{pick} in \texttt{verify.py} reproduce all entries with this test. Since \(n\ge p\), the only time these choices can change the last odd row is \(p=n=5\), \(d\equiv1\pmod5\), as treated above.

For all remaining primes \(p\ge11\), \(p\ne13\), set \(r=0\). If \(d\equiv2\) take \(00L\), giving \((-2,2),(1,2)\) with determinant \(-6\) and norms \(4,7\). Otherwise use list \(U\). Its first vector \((-3,4)\) has norm 13. Its second is \((d K_0,4-2d)\) with nonzero second coordinate. If \(d\equiv0\) take \(e=0\), which works immediately. Else the determinant is a nonconstant linear polynomial in \(K_0\) and the second norm a quadratic with nonzero leading coefficient. Together they exclude at most three residues. Take a working \(K_0\) from \(1,5,9,13\). These are distinct modulo \(p\) and give \(0\le e\le3<f-1\).

This completes the tree construction, the joining lemma applies, and the triangle expansion proves the theorem. \(\square\)

\subsection{A mixed-prime case and explicit groups}\label{D:a-mixed-prime-case-and-explicit-groups}

\textbf{Second theorem.} Keep the index-six, odd-order and class-at-most-three hypotheses. Replace the prime-power condition by
\[
          N/N'\cong (\mathbb Z/n)^2,\qquad
          N'\cong (\mathbb Z/q)^3
\]
for arbitrary odd \(n,q\). The Hamiltonian conclusion still holds.

Indeed \(m=n\) in the earlier notation since \(x,y\) of equal order generate \(D\), so \(d_0=1\). We may take \(q>1\) as the abelian case is settled. Since \(C\) is generated by \(H(x),H(y)\) of orders dividing \(k\), we have
\[
                      q^3=|N'|=k|C|\le k^3,\qquad k\mid q.
\]
Thus \(k=q\), \(C\cong(\mathbb Z/q)^2\) with the indicated generators a basis, and \(C\cap\langle F\rangle=0\) because \(qF=0\). Hence \(A=C\) under projection.

Take \(c=1,r=0\) and choose \(e\) by
\[
\begin{array}{c|rrrr}
 n\bmod8 &1&3&5&7\\ \hline
 5+8e & n+4&n+2&3n-2&n-2 .
\end{array}
\]
These give integers \(0\le e\le (n-3)/2\) for \(n\ge3\), with \(5+8e\) coprime to \(n\). There are no copy joins. Formula (2) holds modulo \(q\) since \(q\mid n\), and the three vectors are
\[
                       (-3,4),\quad (1+4e,2),\quad (-1,0).
\]
Their determinants up to sign are \(2(5+8e),4,2\), all units modulo \(q\). Thus any two steps form a basis and each has order \(q\). \S\ref{D:how-a-branch-joins-the-cycles} through (1) applies verbatim with \(w=q\) and \(|A|=q^2\). The coefficient in (1) is \(-1/2\) modulo \(q\), a unit, so the last lift is a single cycle as required. \(\square\)

\subsubsection{A family realising the hypotheses}\label{D:a-family-realising-the-hypotheses}

Let \(\mathcal F=\langle a,b\mid a^2=b^3=1\rangle\) and let \(K\) be the kernel of the natural map to \(C_6\). Then \(K\) is free on \(u=bab^{-1}a\), \(v=b^2ab^{-2}a\). Here is one direct verification. The contracted graph for \(\mathcal F\) is a tree. A nonbacktracking closed walk from \(\langle b\rangle\) would give a word
\[
              b^{i_1}a b^{i_2}a\cdots b^{i_j}a\in\langle b\rangle
\]
with every \(i_s\) for \(s>1\) nonzero modulo 3, contradicting the free-product normal form. For the latter, each factor acts on alternating lists of nonidentity letters by multiplication at the left end and reduction there. A reduced word sends the empty list to that very list. The graph is connected by generation. By the labels of \S\ref{D:the-graph-and-the-face-increments} it has two copies of \(K\) with steps \(1,u,v\). Contracting the colour-0 matching thus gives a tree on \(K\) with positive edges \(g\to gu,gv\). Connectivity and the absence of nonbacktracking closed walks give the stated free basis.

For any odd \(q\ge3\), work over \(\mathbb Z/q\) in the associative algebra on two noncommuting variables \(X,Y\), discarding all monomials of degree at least four. Let \(I\) consist of the positive-degree terms. Map \(K\) onto
\[
                  N=\langle 1+X,1+Y\rangle\le 1+I
\]
by the displayed basis, in order. Its kernel is characteristic in \(K\). Indeed any endomorphism of \(K\) is represented on evaluated words by substituting the two new generator images minus 1 for \(X,Y\). These lie in \(I\), so substitution is well-defined and preserves identities, including inverses. The kernel is therefore normal in \(\mathcal F\), and the quotient \(G\) by it has normal subgroup \(N\) of index six. Its two defining generators retain their orders by projection.

For clarity, \([1+I^i,1+I^j]\subseteq1+I^{i+j}\) by commuting modulo \(I^{i+j}\), so \(N\) has class at most three. The commutator \((1+X)^{-1}(1+Y)^{-1}(1+X)(1+Y)\) starts with \(1+XY-YX\) through degree two. Its commutators with \(1+X,1+Y\) have cubic parts
\[
                   (XY-YX)X-X(XY-YX),\qquad (XY-YX)Y-Y(XY-YX).
\]
These identities follow by subtracting the products in the two orders and multiplying on the left by the inverse of the reversed product. The coefficients at \(X^2Y\) and \(XY^2\) respectively are \(-1,1\), each absent from the other. Inside \(1+I^2\) multiplication adds the nonconstant parts. These three elements therefore generate a copy of \((\mathbb Z/q)^3\), which equals \(N'\) since the commutator normally generates it and the two further commutators are central. In particular the class is exactly three.

Each generator has order \(n=q\) if \(3\nmid q\) and \(n=3q\) otherwise. Indeed its linear coefficient forces a multiple of \(q\), the quadratic coefficient at power \(q\) vanishes and \(\binom q3\) modulo \(q\) has additive order 1 or 3 respectively, by \(\binom q3=q(q-1)(q-2)/6\). The pure powers are independent modulo \(N'\) by setting one variable to zero at a time. Thus \(N/N'\cong(\mathbb Z/n)^2\), and \(|G|=6n^2q^3\).

For primes \(q\ge5\) these examples lie outside Theorems~\ref{thm:A}--\ref{thm:C}. A quotient onto \(A_4\) is impossible by order, and solvability excludes both \(A_5\) conditions. Every normal subgroup of index six contains \(N\) since a \(q\)-group has trivial image in a group of order six, so equality holds and its class is three. The second theorem also supplies mixed-prime examples, for instance \(q=5^i7^j\) with \(i,j\ge1\).

\section{Abelian covers of the dodecahedron: proof of Theorem~\ref{thm:E}}\label{sec:E}

\subsection{From the group to six coordinates}\label{E:from-the-group-to-six-coordinates}

By Lemma~\ref{lem:contract} it suffices to find a Hamilton cycle in the contracted graph $X$.

In \(G/A\) both generators retain their orders since the quotient is noncyclic. The contraction there is the following graph \(D\) on \(0,\ldots,19\). Take the polygon in numerical order modulo 20 and one chord at each vertex with mate list

\begin{verbatim}
10 8 6 19 17 15 2 14 1 13 0 18 16 9 7 5 12 4 11 3
\end{verbatim}

Use the following oriented faces, numbered from 0 by rows, left to right.

\begin{verbatim}
 0  1  8  9 10       0 19  3  2  1       0 10 11 18 19
 1  2  6  7  8       2  3  4  5  6       3 19 18 17  4
 4 17 16 15  5       5 15 14  7  6       7 14 13  9  8
 9 13 12 11 10      11 12 16 17 18      12 13 14 15 16
\end{verbatim}

The opposite-face involution has image list \(6,11,7,10,9,8,0,2,5,4,3,1\).

Here are details of the small identification in \texttt{check\_group}. Permutations compose right factor first. In \(A_5\) on \(0,\ldots,4\), take \((0\ 1)(2\ 3)\) and \((1\ 2\ 4)\). Close the identity list under right multiplication by the two generators in this order, appending unseen elements. It has size 60. Testing all ordered pairs in it for square and cube equal to the identity respectively and the same generation test gives exactly the 120 simultaneous conjugates under \(S_5\). So we can identify the quotient pair with this pair. The corresponding permutations of the polygon positions are

\begin{verbatim}
 1  0 10  9 13 12 11 18 19  3  2  6  5  4 17 16 15 14  7  8
 0 19 18 11 12 16 17  4  3  2  1  8  7  6  5 15 14 13  9 10
\end{verbatim}

The same list construction and comparison of the two multiplication tables verify the isomorphism. The orbit of \((0,1)\) consists of all 60 arcs. The first generator reverses that arc and the second fixes 0, hence generates its stabiliser. This identifies the cosets and their matching adjacency with \(D\).

The verifier acts on the face strings up to cyclic shift. They are permuted transitively, the opposite involution commutes with the action and each directed edge occurs once. The stabiliser \(P\) of face 0 has order five and fixes face 6. Its orbit on face 1 is \(\{1,2,3,8,9\}\), with the opposite five making up the last orbit. Thus the normaliser is precisely the stabiliser of the pair of opposite faces (the only two fixed by \(P\)). Its other coset swaps the two faces and exchanges the two five-element orbits, also checked on the strings.

The map \(X\to D\) has \(A\) acting freely and transitively on each fibre by left multiplication. Indeed the stabiliser in \(A\) is trivial by the order of the image of \(b\), and equal projected cosets differ by such a translation. The three incident edges project bijectively since the three possible powers of \(b\) give different neighbours downstairs. Choose a representative above 0 and transport it along the path \(0,1,\ldots,19\) to choose the others. In additive \(A\)-coordinates, going along a directed edge adds a fixed element called its voltage, by equivariance. Reverse edges have opposite voltages and the chosen path has zero voltages.

Closed-walk voltages are independent of the choice of representatives by cancellation. They transform under \(G/A\) by its conjugation action on \(A\), since applying \(g\) to a path with endpoints \(v,tv\) gives endpoints \(gv,(gtg^{-1})gv\). In particular the voltage of face 0 is fixed by \(P\). Hypothesis 3 makes that of face 6 its negative. By transitivity, voltages of opposite faces are negatives throughout.

The faces generate the integral circulation lattice. To check this, the graph on faces joined across edges is connected by the strings (face 0 has the five neighbours above, face 6 their opposites, and faces 1 and 4 meet). In the edge-by-face boundary matrix take the 11 rows of a spanning tree of this dual graph and omit one face column. The resulting matrix is a reduced tree incidence matrix with determinant \(\pm1\), by removing leaves. The circulation lattice has rank \(30-20+1=11\), since values on non-tree edges specify it freely by adding the corresponding fundamental cycles. Thus these 11 boundaries are a rational basis and the minor forces integral coefficients for integral circulations.

Use formal voltages in \(\mathbb Z^6\) as follows. The path edges have zero, \(19\to0\) has \(z=(1,0,0,0,0,0)\) and the chords directed from smaller to larger have these voltages.

\begin{verbatim}
source      voltage
   0       0  1  0  0  0  0
   1       0  0  1  0  0  0
   2       0  0  0  1  0  0
   3       0  0  0  0  1  0
   4       0  0  0  0  0  1
   5       0 -1  1  0  0  1
   7       0  0  0  1 -1  1
   9       0  0  0  1  0  0
  11      -1  0 -1  1 -1  0
  12      -1  0  0  0 -1  0
\end{verbatim}

Adding around each face gives opposite values on opposite faces, and the first six values have determinant \(-1\) (\texttt{check\_faces}). Therefore there is a unique homomorphism \(\pi:\mathbb Z^6\to A\) taking the first six formal face values to the actual ones. It agrees on every face, hence on every circulation, hence on every non-tree edge by its fundamental cycle. It is onto because connectivity gives walks from one representative to each of its translates.

Write \(L=\ker\pi\). By hypothesis 2,
\[
                          L\subseteq16\mathbb Z^6.                    \tag{1}
\]
Indeed the composite onto \((\mathbb Z/16)^6\) factors through the same finite group in the source, so this last map is bijective. It remains to prove Hamiltonicity in the formal cover reduced modulo \(L\).

\subsection{Columns, switches and the finite lemma}\label{E:columns-switches-and-the-finite-lemma}

Here is the precise graph lemma. Write \(\mathbb Z^6=\mathbb Z z\oplus\mathbb Z^5\), \(m=|z+L|\), and let \(\Lambda\) be the projection of \(L\) to the last five coordinates. Define \(K\) with basis the rows \(w_i\), indexed from 0, of
\[
 W=\begin{pmatrix}
 -2&1&-1&2&1\\
 0&0&0&-1&1\\
 0&1&0&1&0\\
 0&0&1&1&0\\
 2&-2&0&-1&0
 \end{pmatrix}.
\]
\textbf{Graph lemma.} For any full-rank \(L\) with \(m\ge14\) and \(\Lambda\subseteq2K\) the formal cover modulo \(L\) is Hamiltonian.

Condition (1) implies both hypotheses. In fact \(K\) is the kernel of dot product with \((1,2,2,6,6)\) modulo 8, by testing the rows and \(\det W=8\). Thus \(2K\) contains \(16\mathbb Z^5\).

A column is the lift of the polygon indexed by \(c\bmod\Lambda\). With a chosen integral representative \(c\), its level \(20t+x\) means vertex \(x\) at coordinate \((t,c)+L\) for \(0\le x<20\). It is a cycle of length \(20m\). Different column indices give disjoint cycles and these exhaust the graph. Changing the representative only shifts levels by a multiple of 20. This permits skew relations in \(L\).

Use the following four words of chord sources, numbered from 0.

\begin{verbatim}
7 13  8 0 11 17  3 18 10  1
5 14  6 3  0 11 19  2
5 16 13 8  0  9 12 17
5 14  6 1  7 15  4 16 11 17
\end{verbatim}

Start at the first source at formal coordinate zero. Take its chord, then a polygon edge to the next source, continuing cyclically. The routine \texttt{switch} verifies these adjacencies, formal return to zero and distinct columns within each word. Record for each source its column \(c\), level \(x\) and \(d=\pm1\) such that \(x+d\) was the arrival level of the preceding chord. Thus one switch deletes the pairs \((x,x+d)\) in their respective columns and inserts chords from each \(x\) to the next row's \(x+d\) (using the next row's values). Translating all columns by a common vector and all levels by a common multiple of 20 preserves this rule.

Let \(S\) be the columns of word 2 shifted by minus their lexicographic minimum. In lexicographic order they are

\begin{verbatim}
00000  01000  011-0  01100  10000  101--  101-0  10100
\end{verbatim}

where a minus sign is one coordinate equal to \(-1\). They realise the eight different residues for \(K\). A block is a translate of
\[
         C=\{s+\textstyle\sum_{i=0}^4 e_i w_i:
                          s\in S,\ e_i\in\{0,1\}\}.
\]
This is a transversal of \(2K\) in \(\mathbb Z^5\), by first reducing modulo \(K\) and then taking basis coefficients modulo 2. Number its 256 columns from 0 in lexicographic order of the bit tuple with \(s\) varying fastest in its listed order; the first coordinate \(e_0\) is the most significant bit.

\textbf{Finite lemma.} The 256 columns admit a single spanning cycle. Alternatively, for any row \(j\) of the table below they can be included in a single cycle with one old cycle, using only the indicated old edge. Relative to the new block's origin the old block has offset \(2\sigma w_j\). Each construction leaves all five indicated edges in the new block untouched, including their endpoints as far as switches are concerned.

\begin{verbatim}
j  sigma  translation for extra word 2   insertion   old column   old levels
0    -     (2, 0,2, 0,-1)                   47          176        164 165
1    -     (2,-1,1,-1,-1)                    0           74          4   5
2    +     (2, 0,1,-1, 0)                    0           72         29  30
3    -     (0, 1,0, 1, 0)                   18          183         88  89
4    -     (0, 1,1, 1, 0)                    0           92         15  16
\end{verbatim}

\textbf{Certificate and verification.} Make a catalog in word order. For each word, in column-number order try translating its least column to each column of \(C\). Keep the placement exactly if all its columns are in \(C\). There are 59 entries, numbered from 0. Take this sequence of indices.

\begin{verbatim}
52 22 45 30 36 36  8 30 19 37 26  8 23 46 31 13 58 42 17 38 55
11 50 45  1 24 44 10 29 31 39 35 51 29 57 26 33 43 18 58 27 48
36 28  1  9 20 40 55 54 47 47 20 52 32 40 34 25  2 21  9 53 49
\end{verbatim}

For the initial cycle use this list alone. For an attachment insert the extra word, translated from its original zero start, after the specified number of entries.

Process the list in order. Initially \(E_c=-1\) for each column. For a placement with triples \((c,x,d)\) add \(20k\) to all levels, where
\[
 k=\max_{(c,x,d)}\left(1+\left\lfloor
               \frac{E_c-\min(x,x+d)}{20}\right\rfloor\right).
\]
Update \(E_c\) on its columns to \(20k+\max(x,x+d)\). This puts each cut strictly after all earlier ones in the same column.

The following tests are in \texttt{schedule}, \texttt{trace} and the final loop of \texttt{verify/r5/verify.py}.

\begin{itemize}
\item
  The cut endpoints are distinct by the choice of \(k\); check that all levels lie between 0 and 279. For each inserted edge check the mate and compare the formal voltage to the difference of the two column vectors and level quotients by 20, with the quotient coordinate first.
\item
  Check all new columns occur, with just one cut outside \(C\) for each attachment and none for the initial cycle. Subtract the specified old offset from the outside column to find its index in \(C\). Check the five old ports are in distinct columns and disjoint from all internal cut endpoints in all six cases.
\item
  Make cycles of length 280 on all the columns used, including a dummy old column if present. Delete the listed edges, insert the listed chords, checking that each endpoint then has degree two. Follow the cycle from the first vertex, taking the edge other than the entering one, and test that the first repeat is the start and all vertices have been seen.
\end{itemize}

These are finite positive checks. For \(m>14\) each wrap edge from 279 to 0 simply expands to a path through the extra levels. For an attachment the complement of the one cut in the dummy old column is a single path. Replace it by the path left by cutting the specified edge of \textbf{any} old cycle, matching the corresponding endpoints. This proves the finite lemma. No intermediate list prefix is required to give a connected graph.

\subsection{Assembling the blocks}\label{E:assembling-the-blocks}

Use the finite group \(2K/\Lambda\) as block origins. Their translates of \(C\) partition \(\mathbb Z^5/\Lambda\), by the transversal property. For each \(j\) allow the directed step \(-2\sigma_j w_j\) from a parent to a child, with the signs of the table. These steps generate the group, and nonnegative sums suffice by finiteness. Starting at 0, take a rooted spanning tree by first discovery along these directed edges.

Assign actual integral origins along the tree, beginning with 0 and adding the specified integral step each time. This is important for a skew lattice. Every actual column now has exactly one chosen representative, the corresponding origin plus its member of \(C\). An attachment uses exactly these representatives on both sides, because adding the table's old offset to the child's origin recovers the parent's origin \textbf{in the integers}.

Start with the initial cycle and add children parent first. Each requested old edge was left intact when its block was added. At a given parent each direction can be used by at most one child and the five ports have disjoint endpoints. Earlier attachments at this parent therefore leave the requested edge available. The finite lemma extends the cycle at every step. This proves the graph lemma, including the single-block case. \S\ref{E:from-the-group-to-six-coordinates} and triangle expansion prove the theorem. \(\square\)

\subsection{An equivalent module condition}\label{E:an-equivalent-module-condition}

Here is a useful alternative to hypothesis 3. Form \(R\) on the 12 face symbols with each opposite pair summing to zero and no other relations, with the action of \(A_5\) above. It is free abelian on six symbols with a signed permutation action. Equivalently use the 12 cosets of \(P\), pairing cosets with the same image in the six cosets of its normaliser. This description does not depend on a choice of identification with \(A_5\), since subgroups of order five are conjugate.

\textbf{Claim.} In the setting of the theorem, keeping only hypothesis 1 and generation for the moment, hypothesis 3 is equivalent to \(A\) being an equivariant quotient of \(R\).

One direction follows from the face voltages of \S\ref{E:from-the-group-to-six-coordinates}. For the other, let \(R\to A\) be such a surjection. Write \(B=A_5\), \(D_5=N_B(P)\) and \(s\in D_5\setminus P\). On \(R^P\), \(s\) acts by negation. Indeed a basis consists of face 0 and the sum of the five faces in the orbit of face 1, by the orbits in \S\ref{E:from-the-group-to-six-coordinates}. In particular \(R^{D_5}=0\).

On each primary part of \(A\) away from 5, every \(P\)-fixed element is the image of a \(P\)-fixed element of \(R\) under projection to that part. Lift it, sum the five translates and multiply by an inverse of 5 modulo the exponent. This proves the desired action there.

Write \(T\) for the 5-primary part and \(f:R\to T\) for the projected surjection. We show \(T^{D_5}=0\). First \(T^B=0\). In fact the sum of the actions of a point stabiliser \(H\cong A_4\) in the natural five-point action kills \(R\). For each face symbol, its opposite-pair stabiliser has order 10 and meets \(H\) in order at least \(10\cdot12/60=2\) and at most \(\gcd(10,12)=2\). Its nonidentity element in \(H\) sends the symbol to its negative, since the face stabiliser has order five. Pair the summands accordingly. Thus the same sum kills \(T\), whereas on \(T^B\) it is multiplication by 12, a unit.

For \(v\in T^{D_5}\) define a \(B\)-map \(h:E=\mathbb Z[B/D_5]\to T\) by taking the identity coset to \(v\). Let \(E_0\) be the subgroup of coefficient sum zero. As a \(P\)-module it has a basis permuted regularly by \(P\), the five other cosets minus the fixed coset. Lift \(h|_{E_0}\) to a \(P\)-map \(l:E_0\to R\) by lifting a single basis value through \(f\) and using its translates. The map
\[
                  l_* = \sum_{gP\in B/P} g l g^{-1}
\]
is well-defined, \(B\)-equivariant and projects to \(12h|_{E_0}\). Every \(B\)-map \(E\to R\) is zero since \(R^{D_5}=0\). Precompose \(l_*\) with \(x\mapsto6x-(\sum x_i)\mathbf1\) from \(E\) to \(E_0\), where \(\mathbf1\) is the sum of the six basis vectors. It follows that \(6l_*=0\) and hence \(l_*=0\) by torsion-freeness. Therefore \(h\) vanishes on \(E_0\), so all six basis images agree and are \(B\)-fixed. This gives \(v=0\).

For \(t\in T^P\), the element \(t+st\) is fixed by \(P\) and by \(s\) since \(s^2\in P\). It is thus zero. This finishes the claim. In particular, if the opposite-face relation holds for one generating pair, it holds for all of them.

\subsection{Realisation and comparison}\label{E:realisation-and-comparison}

For \(16\mid m\) use the voltage graph of \S\ref{E:from-the-group-to-six-coordinates} with \(L=m\mathbb Z^6\). It is connected since the six face values generate modulo \(m\) and one can base the faces at a common vertex by out-and-back paths. Identify its deck translations with \(A=R/mR\) via the formal face basis.

Every element \(g\in B\) lifts. For a proof, fix a vertex above 0 and choose any target above \(g0\). Represent an arbitrary lifted vertex by a walk from the fixed vertex, project the walk, apply \(g\) downstairs and lift from the target. This is independent of the walk. Indeed any two choices differ by a closed walk of zero voltage, and its image again has zero voltage because the face action on \(R/mR\) transforms all circulation voltages, by the integral generation in \S\ref{E:from-the-group-to-six-coordinates}. The resulting map preserves adjacency by extending walks and is invertible by the inverse construction. It conjugates translations by the indicated action on \(A\), by using a closed walk of any given voltage. These lifts form a group \(G_m\) with kernel exactly the translations, since a lift is determined by one vertex image by unique path lifting. Thus \(|G_m|=60m^6\).

This group acts regularly on arcs of the cover. Downstairs the action is regular on arcs and upstairs the translations are regular on the lifts of any one arc. Fix an arc. The unique element taking it to its reverse is an involution, since reversal commutes with automorphisms. The stabiliser of its initial vertex has order three and cycles the outgoing arcs. Choose either generator of that stabiliser. These two elements generate \(G_m\), since by right multiplication on arc labels one can turn at the current vertex or reverse the arc, reaching every arc by connectivity. They have the required orders, and the claim of \S\ref{E:an-equivalent-module-condition} applies to \(A=R/mR\). This establishes the announced examples for all pairs.

In fact all groups in the theorem have no order-six quotient. In any solvable image, quotienting further by the image of \(A\) gives a solvable image of the perfect group \(A_5\), hence the trivial group. (For example 3-cycles generate \(A_5\), and each is conjugate to its inverse by a double transposition, so the abelianisation is trivial.) The original solvable image is therefore abelian and is a quotient of \(A\) with trivial \(B\)-action. Since each generating face symbol of \(R\) can be sent to its negative, any such quotient has exponent at most two. This excludes order six and also excludes \(A_4\). Moreover \(G''\) maps onto \(A_5\). If \(G''\cong A_5\) then \(G''\cap A=1\) and the two normal subgroups commute. This would make the \(B\)-action on \(A\) trivial, contradicting hypothesis 2 by the same exponent bound. Hence these examples are outside Theorems~\ref{thm:A}--\ref{thm:D} and Corollary~\ref{cor:B}.

\section{Computations}\label{sec:comp}

The programs are archived with the paper at Zenodo, \href{https://doi.org/10.5281/zenodo.25879946}{doi:10.5281/zenodo.25879946},
and in the folder \texttt{cubic-cayley-two-three} of \url{https://github.com/jvvk/mathematics} (tag
\texttt{cubic-cayley-two-three-v1}).
The ancillary folders \texttt{verify/r1}--\texttt{verify/r5} contain, for each of Theorems~\ref{thm:A}--\ref{thm:E},
a checker \texttt{verify.py} for every finite step of the proof, with its certificates, and a separate end-to-end
test that builds Hamilton cycles in sample graphs and checks every edge. The checkers use only the Python standard
library and run in under ten seconds each. Their outputs are:
\begin{itemize}
\item Theorem~\ref{thm:A}: $45$ rectangle certificates and $17$ small covers; end-to-end cycles up to $110{,}592$ vertices of $X$.
\item Theorem~\ref{thm:B}: the eligible-pair facts for $A_5$ and $\mathrm{SL}(2,5)$, two base polygons and $2\times252$
switch certificates, four small words; end-to-end cycles up to $311{,}040$ vertices of $X$.
\item Theorem~\ref{thm:C}: the pairing lemma on about $22{,}000$ parameter domains and six small words; end-to-end cycles up to $155{,}648$ vertices.
\item Theorem~\ref{thm:D}: the arithmetic table for $p=3,5,7,13$ and the general primes through $997$, and, as a test of formulas (2)--(4) of \S\ref{sec:D}
rather than a step of the proof, $197$ explicit face trees for odd $n\le19$ and eight choices of $(c,d,t)$; end-to-end cycles up to $322{,}102$ vertices.
\item Theorem~\ref{thm:E}: the $A_5$ identification, the face basis and six block certificates; one end-to-end cycle on
$335{,}544{,}320$ vertices of $X$ (a program in C++).
\end{itemize}
Independently of these programs and sharing no code with them (folder \texttt{verify/independent}), the theorems were
tested on Cayley graphs built directly from group elements (permutation groups, matrix groups, and groups given by
presentations through coset enumeration), with Hamilton cycles found by a constraint solver or a rotation search and
then checked edge by edge. Examples: every generating pair of $A_5$ and of $A_5\times C_2$ (Cayley graphs);
$\mathrm{GL}(2,3)$, of order $48$, with the normal subgroup $Q_8$ of index six (Theorem~\ref{thm:C}; backtracking on
$X$); groups with class-two kernels, of orders $162$ and $192$; two groups of order $18{,}750$, one for each
order-six quotient, with an index-six kernel of class exactly three and exponent five (Theorem~\ref{thm:D}; coset
graphs $X$); and, for the graph lemma of Theorem~\ref{thm:E}, formal covers with $m=14,15$ (up to $76{,}800$
vertices), far smaller than the covers the theorem needs. These tests are evidence, not part of any proof.

\section{Open problems}\label{sec:open}

The full question remains open. The proofs above leave three clear gaps.
\begin{enumerate}
\item \emph{Groups with no useful quotient.} Every proof needs a quotient of order six or a quotient $A_4$ or $A_5$
with a nilpotent kernel. A nonabelian simple group other than $A_5$ (which Corollary~\ref{cor:B} covers), such as $\mathrm{PSL}(2,p)$ for
$p\ge7$, has neither, and is the natural next case.
\item \emph{Higher class.} In class three and even order, and in class four, the face products transported to a
common basepoint no longer agree, and a single boundary product need not generate the fibre.
\item \emph{Other divisibility.} Theorem~\ref{thm:E} assembles blocks of $256$ columns; its graph lemma needs $m\ge14$
and the projected relation lattice inside $2K$ (\S\ref{sec:E}), and the kernel is assumed to map onto
$(\mathbb Z/16)^6$ because that is a sufficient condition for both. The switches
themselves close integrally, so the obstruction for other moduli is this block transversal condition; covers of the
dodecahedron without the opposite-face relation are not reached at all.
\end{enumerate}

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the proofs of
Theorems~\ref{thm:A}--\ref{thm:E} and wrote the certificate programs. Anthropic's Claude (Opus~5.5) checked the proofs,
reran the programs, wrote independent checkers for the certificates, tested the theorems on independently constructed
groups, checked the citations against the sources and drafted the text. OpenAI's Codex also refereed the draft. The author is
responsible for the content.

\end{document}